\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\hypersetup{pdftitle={The Bradley-Terry Score Equations III: Boundary Multiplicities of the Score Map},pdfauthor={Adam Guetz}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newtheorem*{maintheorem}{Theorem}

\numberwithin{equation}{section}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cC}{\mathcal{C}}

\newcommand{\OSb}{\overline{\mathrm{OS}}}
\newcommand{\dlog}{\operatorname{dlog}}
\newcommand{\Res}{\operatorname{Res}}

\title[The Bradley--Terry score equations III]{The Bradley--Terry Score Equations III:\\ Boundary Multiplicities of the Score Map}
\author{Adam Guetz}
\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status.}
\date{December 14, 2026}

\begin{document}

\begin{abstract}
On the four-cycle with unit weights, a fibre of the Bradley--Terry score map can consist of a single boundary point of
length three, while the Gram matrix of the chamber forms has corank two. We explain the discrepancy for every
connected comparison graph with positive edge weights. Away from the pole hyperplanes, the corank of the Gram matrix
equals the length of the intersection of the fibre, as a scheme, with the reduced boundary of the model in edge
coordinates (the probabilities that one item beats another). The closure of the model in a product of projective
lines is a normal toric variety, and the score map on its affine part is finite and flat. Pairing the chamber forms with their
images under the inversion of all rates gives a constant positive definite matrix, which normalises the Gram matrix
to a presentation of the intersection of the fibres with the boundary. For the round robin this gives, off the pole
hyperplanes, an inclusion--exclusion formula for the corank where nested facet hyperplanes meet. We also determine the
signature of the Gram matrix inside the polytope of scores, so that, where the solutions are simple, the real
solutions other than the positive one cancel in pairs when counted with the sign of the Jacobian in logarithmic coordinates; and we factor the
coefficient of each simple pole of the Gram matrix through the problems on the two sides of a cut.
\end{abstract}

\maketitle

\section{Introduction}

In the Bradley--Terry model item $i$ beats item $j$ with probability $\theta_i/(\theta_i+\theta_j)$,
and given the comparisons of a connected graph $\Gamma$, with $m_e$ comparisons on the edge $e$, the
maximum likelihood estimate solves the score equations $W(\theta)=w$: each item's expected number of
wins equals its observed number. Over the complex numbers these equations have $\beta(\Gamma)$
solutions for general $w$, the number of bounded chambers of an arrangement $\cD_\Gamma$ \cite{G}.
The companion manuscript \cite{CF} studies the canonical forms of these chambers, the chamber
forms, as elements of the Aomoto cohomology at the exponents of the score equations, and their Gram
matrix $G(w)$ under Lam's form \cite{Lam}: the chamber forms are a basis exactly off the facet
hyperplanes $H_S$ on which the side of a cut containing a fixed item loses every comparison across
it, $G$ drops rank there, and $G$ has simple poles on the other half of the facet hyperplanes. This
note studies the same hyperplanes from the side of the score map.

The central result is Theorem~\ref{thm:boundary}. Write the model in edge coordinates, the
probabilities $p_e$ that one end of an edge beats the other, and let $V_\Gamma$ be its closure. On
$V_\Gamma$ the score map is the restriction of an affine-linear map, finite and flat for positive
weights (Theorems~\ref{thm:finite} and~\ref{thm:flat}). Let $D$ be the boundary of $V_\Gamma$ over the
score vectors on no pole hyperplane, with its reduced structure, $F_w$ the fibre over $w$ as a scheme,
and $M$ the constant positive definite matrix of Theorem~\ref{thm:M} below.

\begin{maintheorem}[Theorem~\ref{thm:boundary}]
Let $\Gamma$ be connected with positive weights, and let $w$ lie on no pole hyperplane. Then
\[
\beta(\Gamma)-\operatorname{rank}G(w)=\operatorname{length}(F_w\cap D),
\]
the length of the intersection of the fibre, as a scheme, with the reduced boundary. Near $w$ the
chamber forms, and their images under the inversion of all rates, divided by the invariant form of the
torus, are bases of the pushforwards of the ideal of $D$ and of the structure sheaf, and in these bases
the inclusion has the matrix $M^{-1}G$.
\end{maintheorem}

Why does it matter which length occurs? On the unit four-cycle at $w=(1,2,1,0)$ the fibre consists
of one point. Its coordinate ring is $\C[a]/(a^3)$, but the Gram matrix has corank two. Intersecting
the fibre with the reduced boundary gives $\C[a]/(a^2)$. It is this second length that the Gram matrix
measures (Example~\ref{ex:fourcycle}). So the corank is neither the number of boundary points of the
fibre nor the length of the part of the fibre supported there; three items already separate the corank
from the second of these (Example~\ref{ex:three}).

The theorem explains why the drop of rank of $G$ on a facet hyperplane equals the number of solutions
that leave the complement there, and for the round robin it turns an observed inclusion--exclusion
formula for the corank into a theorem (Theorem~\ref{thm:nested}). The boundary argument does not
use the nonresonance theorem on which part of \cite{CF} rests (Section~\ref{sec:used}).

\emph{The series.} This paper is one of four on the score map of the Bradley--Terry model, read in
this order: the number of its complex solutions \cite{G}, the canonical forms of the bounded chambers
that count them \cite{CF}, the score map at the boundary of its fibres (this paper), and its real
solutions inside the score polytope \cite{R}. As in the other three, the \emph{round
robin} is the complete graph $K_n$ with positive weights, and the \emph{unit round robin} has every
$m_{ij}=1$. Every result here holds for arbitrary positive edge totals $m_e$; where the round robin is
named, any positive weights are allowed, and unit weights appear only in examples and computations.

Section~\ref{sec:setting} fixes the notation and lists what is used from \cite{G} and \cite{CF}.
The proof of Theorem~\ref{thm:boundary} joins two pieces. Section~\ref{sec:inv} constructs the first:
replacing every rate by its inverse exchanges the two halves of the facet hyperplanes, and the matrix
$M$ pairing the chamber forms with their inverted images does not depend on $w$, is positive definite,
and satisfies $G(w^\vee)=MG(w)^{-1}M$ (Theorem~\ref{thm:M}). Section~\ref{sec:finite} constructs the
second: in edge coordinates the score map is finite (Theorem~\ref{thm:finite}), and, as the closure of
the model is a normal toric variety (Proposition~\ref{prop:toric}), flat (Theorem~\ref{thm:flat}).
Section~\ref{sec:nested} joins them in Theorem~\ref{thm:boundary}, derives the nested formula for the
round robin from a lemma on lengths (Lemma~\ref{lem:length}, Theorem~\ref{thm:nested}), and determines
the signature of $G$ inside the polytope of scores, with a signed count of the real solutions
(Theorem~\ref{thm:signature}, Corollary~\ref{cor:signedcount}) that \cite{R} takes up.
Section~\ref{sec:pole} gives a further result: the coefficient of each simple pole of $G$ is the product
of Lam's forms for the problems on the two sides of a cut (Theorem~\ref{thm:pole}), through a bilinear
splitting of Lam's flag residues at a flat (Theorem~\ref{thm:splitform}). Section~\ref{sec:comp} lists
the computations that test these statements, and Appendix~\ref{sec:trees} writes the numerators of the
round-robin chamber forms as sums over the trees of a triangulation, by a theorem of \cite{BFLR}.

\section{Setting and what is used}\label{sec:setting}

\subsection{The arrangement and the pairing}
Let $\Gamma$ be a connected graph on $[n]=\{1,\dots,n\}$, $n\ge2$, with a positive real number
$m_e$ on each edge $e$, and write $\delta U$ for the set of edges between $U$ and
$U^c=[n]\setminus U$ and $m(\Gamma')=\sum_{e\in\Gamma'}m_e$. The score map is
\[
W_i(\theta)=\sum_{k\sim i}m_{ik}\,\frac{\theta_i}{\theta_i+\theta_k}\qquad(i\in[n]),
\]
and a score vector is a point $w\in\C^n$ with $\sum_iw_i=m(\Gamma)$. Put $\theta_n=1$ and
$t=(\theta_1,\dots,\theta_{n-1})$, $t_n=1$. Let $\cA_\Gamma\subset\C^n$ be the central arrangement of
the hyperplanes $x_i=0$ and $x_i+x_j=0$ $(ij\in\Gamma)$, and $\cD_\Gamma\subset\C^{n-1}$ its slice
$x_n=1$; we write $\mathcal M_\Gamma=\C^{n-1}\setminus\cD_\Gamma$ for the complement. The score
equations $W(t)=w$ are the critical equations of
\[
\varphi_w=\prod_{i<n}t_i^{-w_i}\prod_{ij\in\Gamma}(t_i+t_j)^{m_{ij}},
\]
with the exponents $a_{x_i}=-w_i$ and $a_{x_i+x_j}=m_{ij}$, which sum to $0$
\cite[(1.1), (1.2)]{CF}. For generic $w$ the score map has $\beta(\Gamma)$ preimages in
$\mathcal M_\Gamma$, the number of bounded chambers of $\cD_\Gamma$ \cite[Theorems~1.2, 1.7]{G}; for
the round robin ($\Gamma=K_n$) this is the ordered Bell number $a(n-1)$, whatever the weights. For
$U\subseteq[n]$ put $\ell_U(w)=m(\Gamma[U])-\sum_{i\in U}w_i$ and $H_U=\{\ell_U=0\}$. Let $\cC$ be the
set of $U$ with $\emptyset\ne U\subsetneq[n]$ and $\Gamma[U]$ connected. A \emph{facet set} is an
$S\in\cC$ with $n\in S$ and $\Gamma[S^c]$ connected, and an \emph{open set} is an $S\in\cC$ with
$n\in S$ and $\Gamma[S^c]$ disconnected (a complete graph has none); a \emph{pole set} is a $T\in\cC$
with $n\notin T$. Put $\kappa_U=\beta(\Gamma[U])\,\beta(\Gamma[U^c])$, where $\beta$ of a single vertex is $1$ and
of a disconnected graph is $0$ \cite[Lemma~3.3]{CF}.

Let $\OSb^{\,\bullet}$ be the Orlik--Solomon algebra of $\cD_\Gamma$, realised as the algebra of
logarithmic forms on $\mathcal M_\Gamma$ generated by the $\dlog f$ for the forms $f$ of
$\cD_\Gamma$; it is the reduced Orlik--Solomon algebra of $\cA_\Gamma$ \cite[Section~3.1]{CF}. Put
$\omega_w=\dlog\varphi_w$ and $H^{n-1}(w)=\OSb^{\,n-1}/\omega_w\wedge\OSb^{\,n-2}$. The
\emph{chamber forms} $\Omega_P$ are the canonical forms of the bounded chambers $P$ of
$\cD_\Gamma$. Lam's form \cite[Definition~5.6]{Lam} is
\begin{equation}\label{eq:flagsum}
\langle x,y\rangle=\sum_{F_\bullet}\frac{\Res_{F_\bullet}x\,\Res_{F_\bullet}y}{\prod_{i<n}a_{F_i}},
\end{equation}
the sum over the complete flags $F_1\subset\cdots\subset F_{n-1}$ of proper flats of $\cA_\Gamma$,
with $a_F=\sum_{H\supseteq F}a_H$. It is a rational function of the exponents; on the top degree
of the reduced algebra we use it through the isomorphism of \cite[Proposition~4.6,
Corollary~5.12]{Lam}, as in \cite[Section~4.3]{CF}. The residue $\Res_{F_\bullet}$ is the
composite of the residues along the successive atoms \cite[Definition~5.2]{Lam}, and on a
monomial $e_{s_1}\wedge\cdots\wedge e_{s_k}$ it is $0$ unless the flag is generated by
$\{s_1,\dots,s_k\}$, and then the sign of the permutation that lists the generators of
$F_1,F_2\setminus F_1,\dots$ in order \cite[Definition~5.4, Lemma~5.5]{Lam}. For a chamber,
$\Res_{F_\bullet}\Omega_P\in\{0,\pm1\}$ and it is nonzero exactly on the flags of flats spanned by
faces of the closure of $P$ \cite[Lemmas~5.13, 5.19]{Lam}. We write $G(w)=(\langle\Omega_P,\Omega_Q\rangle)$
at the exponents $a(w)$, the \emph{Gram matrix}.

\subsection{What is used from the two earlier manuscripts}\label{sec:used}
From \cite{CF} we use:
(U1) the trace formula \cite[Theorem~1.6, Proposition~6.1]{CF}: at a score vector $w$ where the
fibre of the score map is $\beta(\Gamma)$ nondegenerate points of $\mathcal M_\Gamma$, for instance
any real $w$ with $w_i<0$ for $i<n$, for all $x,y\in\OSb^{\,n-1}$,
\[
\sum_p\frac{\hat h_x(p)\hat h_y(p)}{\det J_W(p)}=(-1)^{n-1}\langle x,y\rangle(a(w)),
\]
where $x=\hat h_x\,du_1\wedge\cdots\wedge du_{n-1}$ in $u=\log t$ and $J_W=(\partial W_i/\partial
u_j)_{i,j<n}$;
(U2) the denominators \cite[Lemma~4.6]{CF}: for every $x\in\OSb^{\,n-1}$ and bounded chamber $Q$,
the reduced denominator of $\langle x,\Omega_Q\rangle(a(w))$, as a function of $w$, is a product of
distinct $\ell_T$ over pole sets $T$ with $\Gamma[T^c]$ connected and of positive constants; and
\[
\det G(w)=\pm\,c_{\Gamma,m}\prod_{S}\ell_S(w)^{\kappa_S}\Big/\prod_T\ell_T(w)^{\kappa_T},
\]
over the facet sets $S$ and the pole sets $T$ with $\Gamma[T^c]$ connected, where
$c_{\Gamma,m}=\prod_Xa_X^{-\beta(\cA_\Gamma|_X)\beta(\cA_\Gamma/X)}$ over the balanced flats $X$
\cite[Lemma~3.1]{CF}, a positive constant;
(U3) for $U\ne V$ in $\cC$ the functions $\ell_U$, $\ell_V$ are not proportional unless $V=U^c$, and
$\ell_{U^c}=-\ell_U-m(\delta U)$ \cite[Lemma~3.5]{CF};
(U4) if $\ell_S(w)\ne0$ for every $S\in\cC$ with $n\in S$ the chamber forms are a basis of
$H^{n-1}(w)$ \cite[Proposition~4.11]{CF}, and the pairing vanishes on $\omega_w\wedge\OSb^{\,n-2}$ as a
rational function of $w$, so at every $w$ where it is regular \cite[(L1)]{CF};
(U5) the rank statements \cite[Theorems~4.8, 4.19]{CF}: at a general point of $H_S$, $S$ a facet
set, $G$ has rank $\beta(\Gamma)-\kappa_S$; at a general point of $H_T$, $T$ a pole set with
$\Gamma[T^c]$ connected, $G$ has simple poles, the coefficient $(\ell_TG)|_{H_T}$ has rank $\kappa_T$
and $G^{-1}$ is regular of rank $\beta(\Gamma)-\kappa_T$; and the observation
\cite[Remark~4.21]{CF} recalled in Section~\ref{sec:nested}.
From \cite{G} we use the degree of the score map and the bounded chambers of the round robin
\cite[Theorems~1.2, 1.7, Proposition~2.5, Corollary~2.6]{G}. Nothing here uses the nonresonance theorem
\cite[Theorem~4.2]{CF}, which rests on a preprint of 2026.

Every proper flat $F$ of $\cA_\Gamma$ is described by a general point $x$ of it: let
$U(F)=\{i:x_i=0\}$; the hyperplanes containing $F$ are the $x_i$ with $i\in U(F)$, the edges of
$\Gamma[U(F)]$, and some edges with both ends outside $U(F)$, the \emph{crossing edges} of $F$
\cite[proof of Lemma~3.1]{CF}. So
\begin{equation}\label{eq:aF}
a_F(a(w))=\ell_{U(F)}(w)+c_F,\qquad c_F=\sum_{\text{crossing edges of }F}m_e\ \ge0 .
\end{equation}
If $U(F)=\emptyset$, $F$ consists of edge hyperplanes only and $a_F=c_F>0$; we call such $F$ an
\emph{edge flat}. If $U(F)\ne\emptyset$, $a_F(a(w))$ is a nonconstant affine function of $w$,
since $U(F)\ne[n]$.

\section{Inversion and a constant matrix}\label{sec:inv}

Let $\iota(t)=(1/t_1,\dots,1/t_{n-1})$, the inversion of all rates (with $t_n=1$ fixed), and
$w^\vee=\deg_m-w$, where $\deg_m(i)=\sum_{k\sim i}m_{ik}$.

\begin{lemma}\label{lem:iota}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item $\iota$ preserves $\mathcal M_\Gamma$, $\iota^*\varphi_w=\varphi_{w^\vee}$, $W\circ\iota=\deg_m-W$,
and $\det J_W(\iota(p))=\det J_W(p)$. So $\iota$ maps the fibre of the score map over $w$
bijectively onto the fibre over $w^\vee$, and the hypothesis of the trace formula holds at $w$ if
and only if it holds at $w^\vee$.
\item $\iota^*$ is an automorphism of $\OSb^{\,\bullet}$ with $\iota^*\omega_w=\omega_{w^\vee}$, so it
induces an isomorphism $H^{n-1}(w)\to H^{n-1}(w^\vee)$. On generators,
$\iota^*\dlog t_i=-\dlog t_i$, $\iota^*\dlog(t_i+t_j)=\dlog(t_i+t_j)-\dlog t_i-\dlog t_j$ and
$\iota^*\dlog(1+t_i)=\dlog(1+t_i)-\dlog t_i$.
\item $\ell_U(w^\vee)=\ell_{U^c}(w)$, so $w\mapsto w^\vee$ maps $H_U$ onto $H_{U^c}$; and
$S\mapsto S^c$ is a bijection from the facet sets onto the pole sets $T$ with $\Gamma[T^c]$
connected, with $\kappa_S=\kappa_{S^c}$.
\item For all $x,y\in\OSb^{\,n-1}$, $\langle\iota^*x,\iota^*y\rangle(a(w^\vee))=\langle x,y\rangle(a(w))$
as rational functions of $w$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\iota$ maps $t_i$, $t_i+t_j=(t_i+t_j)/(t_it_j)\circ\iota$ and $1+t_i$ to nonvanishing multiples
of the same forms on $\mathcal M_\Gamma$. Substituting,
$\varphi_w(1/t)=\prod_it_i^{w_i-\deg_m(i)}\prod_{ij}(t_i+t_j)^{m_{ij}}=\varphi_{w^\vee}(t)$, and
$W_i(1/t)=\sum_km_{ik}t_k/(t_i+t_k)=\deg_m(i)-W_i(t)$. In $u=\log t$, $\iota$ is $u\mapsto-u$, so
$-J_W(-u)=-J_W(u)$.
(b) $\iota^*$ maps the generators as stated, so it maps $\OSb^{\,\bullet}$ to itself, and
$\iota^2=1$; $\iota^*\omega_w=\dlog\iota^*\varphi_w=\omega_{w^\vee}$.
(c) $\ell_U(w^\vee)=m(\Gamma[U])-\sum_{i\in U}\deg_m(i)+\sum_{i\in U}w_i
=-m(\Gamma[U])-m(\delta U)+\sum_{i\in U}w_i$, and $\ell_{U^c}(w)$ is the same, since
$\sum_iw_i=m(\Gamma)$. The rest is the definition of $\kappa$.
(d) Write $x=\hat h_x\,du$. Then $\iota^*x=(-1)^{n-1}\hat h_x(-u)\,du$, and by (a) the trace formula
(U1) at $w^\vee$ for $\iota^*x,\iota^*y$ is, term by term, the trace formula at $w$ for $x,y$. Both
hold on the Zariski dense set of real $w$ with $w_i<0$ for $i<n$.
\end{proof}

Put $M_{PQ}(w)=\langle\Omega_P,\iota^*\Omega_Q\rangle(a(w))$ for bounded chambers $P,Q$; $M$ is the
\emph{mixed matrix}. For a vertex $v$ of $\cD_\Gamma$ all of whose coordinates are nonzero, the
flats of the hyperplanes through $v$ are edge flats; the hyperplanes through $v$ are the
$x_i+x_j$ with $v_i=-v_j$, where $v_n=1$, so $v_i=\pm1$ and the edges with $v_i\ne v_j$ form a
connected spanning bipartite graph $\Gamma_v$ (this is the flat being a point). Call such a vertex
an \emph{edge vertex}. For chambers $P,Q$ having $v$ as a vertex put
\[
M^{(v)}_{PQ}=\sum_{F_\bullet}\frac{\Res_{F_\bullet}\Omega_P\,\Res_{F_\bullet}\Omega_Q}{\prod_{i<n}a_{F_i}},
\]
the sum over the complete flags with $F_{n-1}=\{v\}$; every flat in it is an edge flat, with the
positive constant exponent $c_F$, and $a_{\{v\}}=m(\Gamma_v)$. It is the local pairing of the
tangent cones of $P$ and $Q$ at $v$.

\begin{theorem}\label{thm:M}
Let $\Gamma$ be connected with positive $m$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item $M$ does not depend on $w$. It is the value of the Gram matrix at infinity: for every
$w_0$ and every $v$ with $\sum_iv_i=0$ and $\sum_{i\in U}v_i\ne0$ for all $\emptyset\ne
U\subsetneq[n]$, $G(w_0+sv)\to M$ as $s\to\infty$. Explicitly
\[
M_{PQ}=\sum_vM^{(v)}_{PQ},
\]
the sum over the edge vertices $v$ common to the closures of $P$ and $Q$.
\item $M$ is symmetric and positive definite, $\det M=c_{\Gamma,m}$, and $\det G(w)\det G(w^\vee)=c_{\Gamma,m}^2$.
\item As rational functions of $w$,
\[
G(w^\vee)=M\,G(w)^{-1}M .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{$M$ is a polynomial in $w$.} By (U2) with $x=\iota^*\Omega_Q$, the reduced denominator of
$M_{PQ}(w)$ divides $\prod_T\ell_T(w)$ over the pole sets $T$ with $\Gamma[T^c]$ connected. By
Lemma~\ref{lem:iota}(d) with $x=\Omega_P$, $y=\iota^*\Omega_Q$ and $\iota^2=1$,
$M_{PQ}(w)=\langle\iota^*\Omega_P,\Omega_Q\rangle(a(w^\vee))$, and by (U2) again its reduced
denominator divides $\prod_T\ell_T(w^\vee)=\prod_T\ell_{T^c}(w)$. The functions $\ell_T$ and
$\ell_{T'^c}$ are distinct affine functions for any two pole sets $T,T'$ (one set contains $n$, the
other does not; (U3)), hence coprime; when $T'=T$, $\ell_{T^c}=-\ell_T-m(\delta T)$ with
$m(\delta T)>0$, parallel to $\ell_T$ and not a multiple of it. So the reduced denominator is a constant.

\emph{$M$ is bounded at infinity.} In the flag sum \eqref{eq:flagsum} for
$\langle\Omega_P,\iota^*\Omega_Q\rangle$ only flags with $\Res_{F_\bullet}\Omega_P\ne0$ occur, and
each term is a constant divided by $\prod_{i<n}a_{F_i}(a(w))$. By \eqref{eq:aF} each factor is a
positive constant or a nonconstant affine function of $w$, and along $w_0+sv$ the latter grows
linearly in $s$, as $\sum_{i\in U}v_i\ne0$. So every term has a finite limit as $s\to\infty$, which
is $0$ unless every flat of the flag is an edge flat. A polynomial that stays bounded along
$w_0+sv$ for a general $v$ is constant. Hence $M$ is constant and equals the sum of the terms of
edge flags.

\emph{Residues of $\iota^*\Omega_Q$ along edge flags.} Let $F_\bullet$ be a flag of edge flats,
ending at the point $\{v\}$. The residue $\Res_{F_\bullet}$ is computed on any lift to the exterior
algebra on the generators, monomial by monomial, and it vanishes on every monomial containing a
generator whose hyperplane does not contain $v$, in particular on every monomial containing some
$\dlog t_i$. The substitution of Lemma~\ref{lem:iota}(b), applied to the generators, lifts
$\iota^*$ to the exterior algebra and changes a monomial in edge generators only by terms that
contain some $\dlog t_i$, and it maps a monomial containing some $\dlog t_i$ to a sum of such
monomials. So $\Res_{F_\bullet}\iota^*\Omega_Q=\Res_{F_\bullet}\Omega_Q$. The terms of edge flags in
$\langle\Omega_P,\iota^*\Omega_Q\rangle$ are therefore those of $\langle\Omega_P,\Omega_Q\rangle$, and
they are nonzero only on flags of faces common to $P$ and $Q$ \cite[Lemma~5.19]{Lam}, whose last flat
is an edge vertex common to both. This gives the formula for $M$ and, since the other terms of
$G(w_0+sv)$ tend to $0$, the limit. The formula is symmetric in $P,Q$. Writing
$r(F_\bullet)=(\Res_{F_\bullet}\Omega_P)_P\in\{0,\pm1\}^{\beta(\Gamma)}$, it reads
\begin{equation}\label{eq:Mpsd}
M=\sum_{F_\bullet}\frac{r(F_\bullet)\,r(F_\bullet)^T}{\prod_{i<n}c_{F_i}},
\end{equation}
the sum over the complete flags of edge flats, with every $c_{F_i}>0$ by \eqref{eq:aF}. So
$x^TMx=\sum_{F_\bullet}(r(F_\bullet)^Tx)^2/\prod_ic_{F_i}\ge0$ for real $x$: $M$ is positive
semidefinite.

\emph{The inversion formula.} At a general $w$ the chamber forms are a basis of $H^{n-1}(w)$ and of
$H^{n-1}(w^\vee)$ (U4), so $\iota^*\Omega_Q\equiv\sum_PC_{QP}(w)\Omega_P$ modulo
$\omega_w\wedge\OSb^{\,n-2}$, with $C$ rational in $w$. Pairing with $\Omega_R$ at $a(w)$, where
the pairing kills $\omega_w\wedge\OSb^{\,n-2}$ (U4), gives $M=G(w)C(w)^T$. By
Lemma~\ref{lem:iota}(d), $G(w^\vee)_{PQ}=\langle\iota^*\Omega_P,\iota^*\Omega_Q\rangle(a(w))=(CG(w)C^T)_{PQ}$.
Substituting $C^T=G^{-1}M$ and $C=M^TG^{-1}=MG^{-1}$ gives (iii), and taking determinants,
$\det G(w)\det G(w^\vee)=(\det M)^2$. By (U2) and Lemma~\ref{lem:iota}(c), in $\det G(w)\det
G(w^\vee)$ the factor $\ell_S(w)^{\kappa_S}$ of a facet set cancels against
$\ell_{S^c}(w^\vee)^{-\kappa_{S^c}}$, and so on; what is left is $\pm c_{\Gamma,m}^2$. As $M$ is real,
$(\det M)^2>0$, so the sign is $+$ and $\det M=\pm c_{\Gamma,m}\ne0$. A positive semidefinite matrix
with nonzero determinant is positive definite, so $\det M>0$ and $\det M=c_{\Gamma,m}$.
\end{proof}

The residue step is where a sign could have entered. The inversion $\iota$ fixes each edge vertex
$v$ and acts as $-1$ on its tangent space, which reverses orientation by $(-1)^{n-1}$; but it also
maps the tangent cone $K$ of a chamber at $v$ to $-K$, and the canonical form of $-K$ is
$(-1)^{n-1}$ times that of $K$, as the form of a cone is homogeneous of degree $0$. The two signs
cancel, in agreement with the computation on generators above.

\begin{corollary}\label{cor:Gtilde}
Let $M^{1/2}$ be the positive definite square root of $M$ and $\widetilde G(w)=M^{-1/2}G(w)M^{-1/2}$.
Then $\widetilde G(w^\vee)=\widetilde G(w)^{-1}$ as rational functions of $w$. The centre
$w_c=\deg_m/2$ of the polytope of scores is its own mirror image and lies on no hyperplane $H_U$;
$G(w_c)$ is regular and invertible, and $\widetilde G(w_c)$ is a real symmetric involution, with
eigenvalues $\pm1$, of the same signature as $G(w_c)$.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:M}(iii) gives $\widetilde G(w^\vee)=M^{1/2}G(w)^{-1}M^{1/2}=\widetilde G(w)^{-1}$. For
$\emptyset\ne U\subsetneq[n]$, $\ell_U(w_c)=m(\Gamma[U])-\frac12\sum_{i\in U}\deg_m(i)=-\frac12m(\delta U)\ne0$,
so $G$ is regular at $w_c$ by (U2) and $\det G(w_c)\ne0$. As $w_c^\vee=w_c$, $\widetilde G(w_c)^2=1$;
it is real and symmetric, and congruent to $G(w_c)$ (Sylvester's law of inertia).
\end{proof}

For a sign pattern $\epsilon\in\{\pm1\}^n$ with $\epsilon_n=1$ let $\Gamma_\epsilon$ be the spanning
subgraph of the edges $ij$ with $\epsilon_i\ne\epsilon_j$, and say that a bounded chamber has pattern
$\epsilon$ if $\epsilon_it_i>0$ on it for $i<n$.

\begin{corollary}\label{cor:blocks}
Let $\Gamma$ be connected with positive $m$. A bounded chamber $P$ of pattern $\epsilon$ has exactly one
edge vertex, the point $t=\epsilon$. So $M_{PQ}=0$ when $P$ and $Q$ have different patterns, and $M$ is
block diagonal, with one block for each $\epsilon$ such that $\Gamma_\epsilon$ is connected; the block of
$\epsilon$ is indexed by the bounded chambers of pattern $\epsilon$, which are as many as the acyclic
orientations of $\Gamma_\epsilon$ whose only sink is $n$ \cite[Proposition~2.5]{G}, and it equals the
local pairing $M^{(\epsilon)}$, a positive definite matrix.
\end{corollary}

\begin{proof}
An edge vertex has coordinates $\pm1$, and on the closure of $P$ we have $\epsilon_it_i\ge0$; so the
only edge vertex the closure can have is $\epsilon$. By Theorem~\ref{thm:M}(i), $M_{PQ}$ is the sum of the
local pairings at the edge vertices common to the closures of $P$ and $Q$, so it vanishes when the
patterns differ. If $\epsilon$ were not a vertex of the closure of $P$, the sum for $M_{PP}$ would be
empty and $M$ would have a zero row, against Theorem~\ref{thm:M}(ii). So every bounded chamber of
pattern $\epsilon$ has the vertex $\epsilon$, and on the chambers of pattern $\epsilon$ the matrix $M$ is
$M^{(\epsilon)}$, a principal submatrix of a positive definite matrix. If some bounded chamber has pattern
$\epsilon$, then $\epsilon$ is an edge vertex and $\Gamma_\epsilon=\Gamma_v$ is connected. Conversely, by
\cite[Proposition~2.5]{G} the bounded chambers of pattern $\epsilon$ correspond to the acyclic
orientations of $\Gamma_\epsilon$ with $n$ as their only sink, and when $\Gamma_\epsilon$ is connected
there is one: $\Gamma_\epsilon$ is bipartite, so the two ends of an edge are at different distances from
$n$ in it, and each edge can be oriented towards the end nearer to $n$.
\end{proof}

For the round robin every $\Gamma_\epsilon$ with $\epsilon\ne\mathbf 1$ is connected, which gives the next
corollary's $2^{n-1}-1$ blocks.

\begin{corollary}[the round robin]\label{cor:Mrr}
For the round robin each bounded chamber $C_B$ has exactly one edge vertex, $t=\epsilon(B)$, the
sign vector of the chamber \cite[Corollary~2.6]{G}. So $M$ is block diagonal, with one block for
each $\epsilon\in\{\pm1\}^{n-1}$ (the entry $\epsilon_n=1$ dropped) having at least one entry $-1$, $2^{n-1}-1$ blocks in all, the
block of $\epsilon$ indexed by the ordered set partitions $B$ with $\epsilon(B)=\epsilon$ and equal to
the local pairing $M^{(\epsilon)}$. The graph $\Gamma_\epsilon$ is $K_{p,q}$ with $q$ the number of
$-1$ in $\epsilon$ and $p=n-q$. When $q=1$ or $q=n-1$ the block has size one: it is the chamber
$([n-1]\setminus\{c\},\{c\})$ when $q=1<n-1$ and the cube $([n-1])$ when $q=n-1$, and its entry is
$\prod_{e\in\Gamma_\epsilon}m_e^{-1}$. For $n=3$, $M$ is diagonal with entries
$1/(m_{12}m_{23})$, $1/(m_{12}m_{13})$, $1/(m_{13}m_{23})$ on $(\{1\},\{2\})$, $(\{2\},\{1\})$,
$(\{1,2\})$. For $n=4$ there are three blocks of size three, for the $\epsilon$ with two entries
$-1$, and four of size one.
\end{corollary}

\begin{proof}
In the coordinates $r_i=\epsilon_it_i$ the closure of $C_B$ is the order polytope of the poset
$P_B$, whose vertices are the indicator vectors of its filters \cite{StanleyPoset}; the only one
with no zero coordinate is $r=\mathbf 1$, that is $t=\epsilon(B)$. The sign vector has
$\epsilon_i=(-1)^{k+1-g}$ on the block $B_g$, so its last block carries $-1$; conversely every
$\epsilon$ with some entry $-1$ arises, from $(\{\epsilon=+1\},\{\epsilon=-1\})$ or from $([n-1])$.
The crossing edges at $\epsilon$ join the items with $\epsilon=+1$, item $n$ included, to those
with $\epsilon=-1$. If $q=n-1$ only the cube has $\epsilon_i=-1$ for every $i<n$; if $q=1<n-1$, with
$\epsilon_c=-1$, an alternating ordered set partition ending in the block $\{c\}$ has at most one
earlier block, which is $[n-1]\setminus\{c\}$. In both cases $\Gamma_\epsilon$ is a star, the
$n-1$ hyperplanes through $\epsilon$ are independent, the tangent cone is simplicial, and the
local flag sum is $\sum_\pi\prod_{k=1}^{n-1}(m_{\pi(1)}+\cdots+m_{\pi(k)})^{-1}=\prod_em_e^{-1}$, the
sum over the orderings of the $n-1$ edges and all signs being $+1$. For $n=4$, an $\epsilon$ with
$q=2$, say $\epsilon_a=+1$, gives the three chambers $(\{a\},\{b,c\})$, $(\{b\},\{a\},\{c\})$,
$(\{c\},\{a\},\{b\})$.
\end{proof}

Theorem~\ref{thm:M}(iii) puts the two rank theorems of \cite{CF} into one statement read at $w$ and
at $w^\vee$.

\begin{corollary}\label{cor:exchange}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item $G(w)^{-1}=M^{-1}G(w^\vee)M^{-1}$. So the poles of $G^{-1}$ lie on the hyperplanes $H_S$ of
the facet sets, they are simple, and $(\ell_SG^{-1})|_{H_S}(w)=M^{-1}\,(\ell_{S^c}G)|_{H_{S^c}}(w^\vee)\,M^{-1}$.
\item At a general point $w$ of $H_S$, $S$ a facet set, $\operatorname{rank}G(w)=\operatorname{rank}G(w^\vee)^{-1}$,
and $w^\vee$ is a general point of $H_{S^c}$. So the statement on the rank of $G$ on the
hyperplane of a facet set \cite[Theorem~4.8]{CF} and the statement on the rank of $G^{-1}$ on the
hyperplane of a pole set \cite[Theorem~4.19]{CF} imply each other, and so do the rank $\kappa_S$ of the
coefficient of the pole of $G^{-1}$ on $H_S$ and the rank $\kappa_{S^c}$ of the coefficient of the
pole of $G$ on $H_{S^c}$.
\item At every $w$ where the chamber forms are a basis of $H^{n-1}(w)$, in particular where
$\ell_S(w)\ne0$ for every $S\in\cC$ with $n\in S$ \textup{(U4)}, $M\,G^{-1}$ is regular and
$\iota^*\Omega_Q=\sum_P\bigl(M\,G(w)^{-1}\bigr)_{QP}\,\Omega_P$ in $H^{n-1}(w)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Invert (iii) and read off the poles of $G(w^\vee)$ from (U2): simple, on the $H_T$ with $T$ a
pole set, $\ell_T(w^\vee)=\ell_{T^c}(w)$. (b) is (iii) with $M$ constant and invertible. (c) At a general $w$ this is
$C=MG^{-1}$ from the proof of Theorem~\ref{thm:M}. Let the chamber forms be a basis of $H^{n-1}(w_0)$, and
choose $\eta_j\in\OSb^{\,n-2}$ such that the $\omega_{w_0}\wedge\eta_j$ are a basis of
$\omega_{w_0}\wedge\OSb^{\,n-2}$. Then the $\Omega_P$ and the $\omega_w\wedge\eta_j$ are a basis of
$\OSb^{\,n-1}$ for $w$ near $w_0$, and
$\iota^*\Omega_Q=\sum_Pc_{QP}(w)\,\Omega_P+\sum_jd_{Qj}(w)\,\omega_w\wedge\eta_j$ with $c$ and $d$ regular near
$w_0$. At a general $w$ near $w_0$ this gives $c=C=MG^{-1}$; so $MG^{-1}$ is regular at $w_0$, with value
$c(w_0)$, and the identity holds at $w_0$.
\end{proof}

Part (a) gives the bound on the poles of $G^{-1}$ along facet hyperplanes \cite[Lemma~4.10(iii)]{CF}
without the expansion of $G^{-1}$ used there. On a facet hyperplane $G$ is singular while $M$ is
invertible, so $C=MG^{-1}$ has a pole there; this is allowed, as the chamber forms are not a basis
on $H_S$.

\section{The score map in edge coordinates}\label{sec:finite}

This section supplies the second piece of the proof of Theorem~\ref{thm:boundary}: written in the win
probabilities, the score map is finite and flat. Orient each edge $e=ij$ and put $p_e=\theta_i/(\theta_i+\theta_j)$, so that $p_{ji}=1-p_{ij}$. The map
$\phi:\mathcal M_\Gamma\to\C^E$, $t\mapsto(p_e)$, is injective, because $\Gamma$ is connected and
$\theta_j/\theta_i=(1-p_{ij})/p_{ij}$. Let $V_\Gamma$ be the Zariski closure of its image, an
irreducible affine variety of dimension $n-1$. The score map is the restriction to $V_\Gamma$ of
the affine-linear map
\[
\overline W:\C^E\to\{w:\textstyle\sum_iw_i=m(\Gamma)\},\qquad \overline W_i(p)=\sum_{e\ni i}m_e\,p_{e,i},
\]
where $p_{e,i}$ is $p_e$ or $1-p_e$ according as $e$ is oriented away from $i$ or towards it. Along
each cycle $C$ of $\Gamma$, oriented cyclically, $\prod_{e\in C}p_e=\prod_{e\in C}(1-p_e)$ on
$V_\Gamma$, since the ratios $\theta_j/\theta_i$ multiply to $1$.

\subsection{Finiteness}

\begin{theorem}\label{thm:finite}
Let the weights $m_e$ be nonzero complex numbers, and suppose $m(F)=\sum_{e\in F}m_e\ne0$ for every nonempty set $F$ of edges such that the graph $(V(F),F)$
is bipartite and every vertex of $V(F)$ has degree at least two in it; for instance $m$ positive.
Then $\overline W:V_\Gamma\to\{\sum w=m(\Gamma)\}$ is proper in the complex topology, hence finite and
surjective. Equivalently, every $p_e$ satisfies a monic polynomial equation with coefficients
polynomial in $w_1,\dots,w_{n-1}$. For positive weights the map has degree $\beta(\Gamma)$, and the
equation can be taken of degree at most $\beta(\Gamma)$.
\end{theorem}

\begin{proof}
\emph{Reduction to the image.} A dense Zariski open subset of an irreducible complex variety is
dense in the complex topology \cite[I.10, Theorem~1]{Mum}. By Chevalley's theorem $\phi(\mathcal
M_\Gamma)$ contains such a subset of $V_\Gamma$. Suppose $q^{(k)}\in V_\Gamma$ with
$\overline W(q^{(k)})$ bounded and $\|q^{(k)}\|\to\infty$. Choose $p^{(k)}\in\phi(\mathcal M_\Gamma)$
with $\|p^{(k)}-q^{(k)}\|<1$; as $\overline W$ is affine, $\overline W(p^{(k)})$ stays bounded and
$\|p^{(k)}\|\to\infty$. So it suffices to show that no sequence in the image has bounded scores and
unbounded edge coordinates.

\emph{The leading edges.} Let $p^{(k)}=\phi(t^{(k)})$ be such a sequence, $\theta^{(k)}=(t^{(k)},1)$,
and $L_k=\max_e|p^{(k)}_e|\to\infty$. Passing to a subsequence, $p^{(k)}_e/L_k\to c_e$ for every
oriented edge, with $|c_e|\le1$ and some $|c_e|=1$; since $1-p_e=p_{\bar e}$, $c_{\bar e}=-c_e$. Let
$S$ be the set of edges with $c_e\ne0$ and $V(S)$ its vertex set. Rescale $\theta^{(k)}$ (which does
not change $p$) so that $\max_{i\in V(S)}|\theta^{(k)}_i|=1$ and pass to a subsequence with
$\theta^{(k)}_i\to\theta^*_i$ for $i\in V(S)$. Put $u_e=1/(\theta_i+\theta_j)$, so that
$p_{e,i}=\theta_iu_e$. For $e=ij\in S$ let $c_{e,i}=\lim p_{e,i}/L_k=\pm c_e\ne0$, so that
$c_{e,j}=-c_{e,i}$. The identity $\theta^{(k)}_jp_{e,i}=\theta^{(k)}_ip_{e,j}$, both sides being
$\theta_i\theta_ju_e$, divided by $L_k$, gives $\theta^*_jc_{e,i}=-\theta^*_ic_{e,i}$, so
$\theta^*_i+\theta^*_j=0$. Let
$Z=\{i\in V(S):\theta^*_i=0\}$. An edge of $S$ has both ends in $Z$ or both outside, and there is a
vertex $i\notin Z$ with $|\theta^*_i|=1$; an edge of $S$ at $i$ has its other end outside $Z$ too.
So the set $S'$ of edges of $S$ with both ends outside $Z$ is nonempty, every edge of $S$ at a
vertex of $V(S')$ is in $S'$, and $\theta^*$ is nonzero on $V(S')$ with $\theta^*_i=-\theta^*_j$ along
$S'$. Hence each component of $S'$ is bipartite, and for $e\in S'$ the limit
$v_e=\lim u_e/L_k=\lim p_{e,i}/(\theta^{(k)}_iL_k)$ exists and is nonzero.

\emph{Bounded scores.} For $i\in V(S')$, $0=\lim W_i/L_k=\sum_{e\ni i}m_e\lim p_{e,i}/L_k
=\theta^*_i\sum_{e\in S',\,e\ni i}m_ev_e$, the edges outside $S$ contributing $0$. So $(m_ev_e)_{e\in
S'}$ lies in the kernel of the unsigned incidence map $B:\C^{S'}\to\C^{V(S')}$, and every vertex of
$V(S')$ has degree at least two in $S'$, all $m_ev_e$ being nonzero. On the other hand
$(L_k(\theta^{(k)}_i+\theta^{(k)}_j))_{e\in S'}=B^T(L_k\theta^{(k)}|_{V(S')})$ lies in the image of
$B^T$ for every $k$ and tends to $(1/v_e)_{e\in S'}$; the image is closed, so
$(1/v_e)=B^Tz$ for some $z$. Then
$m(S')=\sum_{e\in S'}(1/v_e)(m_ev_e)=z^TB(m_ev_e)=0$, against the hypothesis on $m$.

\emph{Finiteness and degree.} So $\overline W|_{V_\Gamma}$ is proper in the complex topology, hence
proper as a morphism \cite[Exp.~XII, Proposition~3.2]{SGA1}. Its fibres are compact affine
varieties, hence finite, and a proper quasi-finite morphism is finite \cite[Th\'eor\`eme~8.11.1]{EGA4}.
A finite morphism preserves dimension, so the image is closed of dimension $n-1$, the whole
target. Integrality of the coordinate ring over $\C[w_1,\dots,w_{n-1}]$ is the definition of finite.
For positive weights, the image of the proper closed subset $V_\Gamma\setminus\phi(\mathcal M_\Gamma)$
has dimension at most $n-2$, so the general fibre lies in the image of $\phi$, where it has
$\beta(\Gamma)$ points \cite[Theorem~1.2]{G}, $\phi$ being injective; and the minimal polynomial of $p_e$ over the function field of the target has degree at most
$\beta(\Gamma)$ and coefficients in the integrally closed ring $\C[w_1,\dots,w_{n-1}]$.
\end{proof}

The condition is not always necessary for the conclusion, but it cannot be dropped: for the
$4$-cycle with $m=(1,1,1,-3)$ around the cycle, the leading-order argument above has a solution,
$v=(c,-c,c,c/3)$, and the computation in Section~\ref{sec:comp} shows that integrality fails. The
sets $F$ in the hypothesis can be smaller than the crossing graph of a balanced flat: a $4$-cycle
inside $K_{2,3}$ is one. For positive $m$ the theorem says that a solution of the score equations
can leave every compact set of edge probabilities only if the scores do.

\begin{remark}\label{rem:toric}
In the edge coordinates the Bradley--Terry model is a log-linear model: for each compared pair the
two outcomes have probabilities proportional to $\theta_i$ and $\theta_j$, the closure of the model
in $(\mathbb P^1)^E$ is a toric variety, the scores are its sufficient statistics, and the score
equations are the equations of Birch's theorem, which give the unique positive solution
\cite[Theorem~1.10]{PS}. Sturmfels and Welker study the model in these coordinates: for the
comparison graphs that arise as incomparability graphs of a poset, which include the round robin,
they show that it is toric and give its ideal, a unimodular Lawrence ideal generated by circuit
binomials \cite[Theorem~7.7]{SW}. Proposition~\ref{prop:toric} below gives the closure, and its
normality, for every connected graph. Theorem~\ref{thm:finite} concerns all complex solutions in the affine chart
$\C^E$, where the factors $\theta_i+\theta_j$ are inverted; we have not found it in the literature
on toric models and likelihood geometry, though our search was not exhaustive.
\end{remark}

\subsection{The round robin: the permutohedral variety}
For the round robin the closure of $\phi(\mathcal M_n)$ in $(\mathbb P^1)^E$ is a familiar toric
variety. Let $X_n$ be the toric variety of the braid fan in $\R^n/\R\mathbf 1$, the normal fan of
the permutohedron $\Pi_n$: the permutohedral variety, smooth and projective of dimension $n-1$
\cite[Sections~3.1, 3.2]{CLS}. Its cones are indexed by the ordered set partitions
$B=(B_1,\dots,B_{k+1})$ of $[n]$, the maximal ones by the orderings of $[n]$, and the torus orbit
$O_B$ of the cone of $B$ has codimension $k$ \cite[Theorem~3.2.6]{CLS}. We use the convention that on
$O_B$ the ratios $\theta_i/\theta_j$ with $i\in B_a$, $j\in B_b$, $a<b$, are $0$: the items of earlier
blocks lose to those of later ones. Write $D_U$ for the divisor $\overline{O_{(U,U^c)}}$,
$\emptyset\ne U\subsetneq[n]$.

\begin{proposition}\label{prop:perm}
For the round robin on $n$ items with positive weights $m$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item The map $\theta\mapsto([\theta_i:\theta_j])_{ij}$ extends to a closed embedding
$X_n\to(\mathbb P^1)^E$, and $V_n=X_n\setminus\bigcup_{ij}\overline{\{\theta_i+\theta_j=0\}}$, an open
subset of $X_n$; in particular $V_n$ is smooth.
\item $V_n\setminus\phi(\mathcal M_n)=\bigcup_UD_U\cap V_n$. The divisors $D_{U_1},\dots,D_{U_k}$ meet
exactly when $U_1,\dots,U_k$ form a chain, and then in $\overline{O_B}$ for the ordered set partition
$B$ with $B_1\cup\cdots\cup B_j=U_j$ (after ordering the chain). Each $D_U\cap V_n$ is nonempty.
\item $\overline{O_B}\cap V_n\cong V_{|B_1|}\times\cdots\times V_{|B_{k+1}|}$, the product of the
varieties of the round robins on the blocks, and on it
\[
\overline W_i=\overline W^{(B_b)}_i+\sum_{a<b}\sum_{j\in B_a}m_{ij}\qquad(i\in B_b),
\]
the score map of the round robin on the block $B_b$ shifted by the wins against the earlier
blocks. So $\overline W$ maps $\overline{O_B}\cap V_n$ into $\bigcap_jH_{B_1\cup\cdots\cup B_j}$,
finitely and onto, of degree $\prod_ba(|B_b|-1)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The braid fan refines the fan of each factor $\mathbb P^1$ (the hyperplane $\theta_i=\theta_j$ in
the dual), so the identity of tori extends to a toric morphism $X_n\to(\mathbb P^1)^E$
\cite[Theorem~3.3.4]{CLS}; its image is closed as $X_n$ is complete, and it is the closure of the
torus. On the chart $U_\sigma$ of a maximal cone, an ordering $\pi$ of $[n]$, the coordinate ring is
$\C[z_1,\dots,z_{n-1}]$ with $z_k=\theta_{\pi(k)}/\theta_{\pi(k+1)}$, the consecutive ratios; the
functions $\theta_i/\theta_j$ with $i$ before $j$ in $\pi$ are monomials in them and are the affine
coordinates of the factors on the chart $\prod_{ij}\{\theta_i/\theta_j\ne\infty\}$, which
contains the image of $U_\sigma$. As every pair is an edge, the $z_k$ themselves are among these
coordinates, so $U_\sigma$ maps isomorphically onto a closed subvariety of that chart. A point of an
orbit $O_\tau$ maps into the chart only if $\tau\subseteq\sigma$, so the preimage of the chart is
$U_\sigma$ and the map is a closed embedding. The coordinate $p_{ij}=1/(1+\theta_j/\theta_i)$ is a
Möbius coordinate on the factor with its pole at $\theta_i+\theta_j=0$, so $\C^E$ is the complement in
$(\mathbb P^1)^E$ of these points, and $V_n$, the closure of the image in $\C^E$, is $X_n\cap\C^E$,
because $X_n\cap\C^E$ is closed in $\C^E$, irreducible, and contains the image as a dense open
subset.
(b) $X_n$ minus its boundary divisors is the torus, and the torus minus the closures of
$\theta_i+\theta_j=0$ is $\phi(\mathcal M_n)$. Two rays span a cone of the braid fan exactly when
their subsets are nested, and a set of rays spans a cone exactly when they form a chain; the orbit
closures meet as the cones do \cite[Theorem~3.2.6]{CLS}. On $O_{(U,U^c)}$ the cross ratios are
$0$ and the ratios within $U$ and within $U^c$ are those of two tori, so points with all
$\theta_i+\theta_j\ne0$ within the blocks exist.
(c) The orbit closure of the cone of $B$ is the toric variety of the star of the cone
\cite[Proposition~3.2.7]{CLS}, the
product of the braid fans of the blocks; in the coordinates of (a), $p_{ij}=0$ for $i\in B_a$,
$j\in B_b$, $a<b$, and the coordinates within a block are those of $V_{|B_b|}$. The formula for
$\overline W$ follows, as each $j$ in an earlier block contributes $m_{ij}p_{ij,i}=m_{ij}$ to $W_i$. On it
$\ell_{U_j}=m(\Gamma[U_j])-\sum_{i\in U_j}\overline W_i=0$, where $U_j=B_1\cup\cdots\cup B_j$. Finiteness and the degree
are Theorem~\ref{thm:finite} for each block.
\end{proof}

For a graph that is not complete the closure of the torus in $(\mathbb P^1)^E$ is described by the
same kind of charts, and total unimodularity of incidence matrices makes it normal. Let
$N_\R=\R^n/\R\mathbf 1$, $M_\Z=\{m\in\Z^n:\sum_im_i=0\}$ its dual lattice, $T=(\C^*)^n/\C^*$ the
torus with characters $\chi^m=\prod_i\theta_i^{m_i}$, and $\Sigma_\Gamma$ the fan in $N_\R$ cut out by
the hyperplanes $u_i=u_j$, $ij\in\Gamma$: its maximal cones are
$\sigma_o=\{u:u_i\ge u_j\text{ for }i\to j\text{ in }o\}$ for the acyclic orientations $o$ of
$\Gamma$. Let $X_\Gamma$ be the closure of $T$ in $(\mathbb P^1)^E$ under
$\theta\mapsto([\theta_i:\theta_j])_{ij}$, which is injective on $T$ as $\Gamma$ is connected.
For $\emptyset\ne U\subsetneq[n]$ let $O_U$ be the set of limits as $s\to0$ of $\lambda_U(s)\cdot x$,
$x\in T$, where $\lambda_U(s)$ multiplies $\theta_i$ by $s$ for $i\in U$, and $D_U$ its closure; for the
round robin these are the divisors of Proposition~\ref{prop:perm}.

\begin{proposition}\label{prop:toric}
Let $\Gamma$ be connected.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item $X_\Gamma$ is the toric variety of the fan $\Sigma_\Gamma$; it is normal and Cohen--Macaulay, and
$V_\Gamma=X_\Gamma\cap\C^E$ is an open subset, normal and Cohen--Macaulay.
\item The torus-invariant prime divisors of $X_\Gamma$ are the $D_U$ with $\Gamma[U]$ and $\Gamma[U^c]$
connected, and every orbit other than $T$ lies in one of them. Near a general point of such a $D_U$,
for $u_0\in U$ and $v_0\notin U$, $s=\theta_{u_0}/\theta_{v_0}$ is a local equation of $D_U$ in a
chart $\C\times(\C^*)^{n-2}$ of $X_\Gamma$ whose other coordinates are ratios within $U$ and within
$U^c$.
\item For such $U$, $D_U\cap V_\Gamma\cong V_{\Gamma[U]}\times V_{\Gamma[U^c]}$, with $p_{e,i}=0$ on the
edges $e$ from $i\in U$ to $U^c$, and on it
$\overline W_i=\overline W^{(U)}_i$ for $i\in U$ and $\overline W_j=\overline W^{(U^c)}_j+\sum_{i\in U,\,ij\in\Gamma}m_{ij}$
for $j\notin U$, the score maps of the two smaller problems, the second shifted. So $\overline W$ maps
$D_U\cap V_\Gamma$ into $H_U$, finitely and onto for weights as in Theorem~\ref{thm:finite}, of degree
$\kappa_U$ for positive weights; $V$ of a single vertex is a point.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) For an orientation $o$ of the edges let $\mathcal U_o\cong\C^E$ be the product of the affine
lines of the factors on which $\theta_i/\theta_j$ is finite, $i\to j$ in $o$. The closure of $T$ in
$\mathcal U_o$ is $X_\Gamma\cap\mathcal U_o$, and it is $\operatorname{Spec}\C[\mathbb NA_o]$ for the
semigroup generated by $A_o=\{e_i-e_j:i\to j\text{ in }o\}$ \cite[Section~1.1]{CLS}, which generates
$M_\Z$ since $\Gamma$ is connected. The matrix with columns $A_o$ is the incidence matrix of the
directed graph $(\Gamma,o)$, totally unimodular \cite[Chapter~19]{Schrijver}. So if $m\in M_\Z$ lies in
the cone spanned by $A_o$, the polyhedron $\{z\in\R^E_{\ge0}:\sum_ez_ea_e=m\}$ is nonempty and has an
integral vertex \cite[Chapter~19]{Schrijver}, and $m\in\mathbb NA_o$: the semigroup is saturated.
A saturated affine semigroup gives a normal ring \cite[Section~1.3]{CLS}, which is Cohen--Macaulay by
Hochster's theorem \cite[Theorem~1]{Hochster}. The $\mathcal U_o$ cover $(\mathbb P^1)^E$, so $X_\Gamma$
is normal and Cohen--Macaulay. For acyclic $o$ the cone $\sigma_o$ is strongly convex of full
dimension and its dual is the cone of $A_o$, so $\sigma_o^\vee\cap M_\Z=\mathbb NA_o$ and
$X_\Gamma\cap\mathcal U_o$ is the affine toric variety $U_{\sigma_o}$. As in the proof of
Proposition~\ref{prop:perm}(a), the identity of $T$ extends to a toric morphism
$\pi:X_{\Sigma_\Gamma}\to(\mathbb P^1)^E$ \cite[Theorem~3.3.4]{CLS} with image $X_\Gamma$, the orbit of a
cone $\tau$ maps into $\mathcal U_o$ exactly when $\tau\subseteq\sigma_o$, so $\pi^{-1}(\mathcal
U_o)=U_{\sigma_o}$, and $\pi$ restricted to it is the isomorphism onto $X_\Gamma\cap\mathcal U_o$ just
described. Since $\pi$ is onto $X_\Gamma$, the $\mathcal U_o$ with $o$ acyclic cover $X_\Gamma$, and $\pi$
is an isomorphism. The rest of (a) is the closing argument of Proposition~\ref{prop:perm}(a), which uses
only that $\Gamma$ is connected.
(b) The rays of $\Sigma_\Gamma$ are the lines of the arrangement, $\R_{\ge0}\mathbf 1_U$ with $\Gamma[U]$ and
$\Gamma[U^c]$ connected, and $\lambda_U$ is the one-parameter subgroup of $\mathbf 1_U$; so the $D_U$ are
the orbit closures of the rays \cite[Proposition~3.2.2, Theorem~3.2.6]{CLS}, every nonzero cone has a ray,
and the chart is the affine toric variety of the ray, with
$\chi^{e_{u_0}-e_{v_0}}=s$ and $\langle e_{u_0}-e_{v_0},\mathbf 1_U\rangle=1$.
(c) On $O_U$ the ratios $\theta_i/\theta_j$ with $i\in U$, $j\notin U$ are $0$ and the ratios within $U$
and within $U^c$ are those of the two tori $T_U$, $T_{U^c}$; so in
$(\mathbb P^1)^{\delta U}\times(\mathbb P^1)^{E(\Gamma[U])}\times(\mathbb P^1)^{E(\Gamma[U^c])}$, $O_U$ is a
point times $T_U\times T_{U^c}$ and $D_U$ is that point times $X_{\Gamma[U]}\times X_{\Gamma[U^c]}$.
Intersecting with $\C^E$ and computing $\overline W$ as in Proposition~\ref{prop:perm}(c) gives the
formula; finiteness, surjectivity and the degree are Theorem~\ref{thm:finite} for the two smaller
problems and \cite[Theorem~1.2]{G}.
\end{proof}

Proposition~\ref{prop:toric}(a) only applies standard facts (closures of tori in charts, saturation
from total unimodularity, Hochster's theorem). For the round robin it gives Proposition~\ref{prop:perm} again, the braid fan being $\Sigma_{K_n}$. For other
graphs $X_\Gamma$ can be singular: for the $4$-cycle $1,2,3,4$ the orientation $1\to2\to3$,
$1\to4\to3$ gives a cone with four facets in a space of dimension three. Different chains of sets can
give the same orbit, and the closure of the orbit of $(U,U^c)$ is a divisor exactly when $\Gamma[U]$
and $\Gamma[U^c]$ are connected, which is \cite[Proposition~3.4]{CF} read on the normal fan of the
zonotope.

\subsection{Flatness and the solutions that leave}

\begin{theorem}\label{thm:flat}
Let $\Gamma$ be connected with positive weights. Then $\overline W:V_\Gamma\to\{\sum w=m(\Gamma)\}$ is
finite and flat. Every fibre, as a scheme, has length $\beta(\Gamma)$, at every score vector, including
the points of the hyperplanes $H_U$ and of their intersections, and the score vectors where solutions
collide. Let $U$ be a set with $\Gamma[U]$ and $\Gamma[U^c]$ connected. At a general point $w$ of
$H_U$ exactly $\kappa_U=\beta(\Gamma[U])\,\beta(\Gamma[U^c])$ points of the fibre lie on $D_U$, each with
multiplicity one, and the score equations have $\beta(\Gamma)-\kappa_U$ solutions in
$\mathcal M_\Gamma$, counted with multiplicity. For the round robin $\kappa_U=a(|U|-1)\,a(n-|U|-1)$.
\end{theorem}

\begin{proof}
$V_\Gamma$ is Cohen--Macaulay (Proposition~\ref{prop:toric}(a)), the target is regular of the same
dimension, and the fibres of the finite map are finite (Theorem~\ref{thm:finite}); so $\overline W$ is
flat \cite[Theorem~23.1]{Mat}. A finite flat map is given by a locally free sheaf of algebras, of
constant rank equal to the degree $\beta(\Gamma)$, which is the length of every fibre.

Let $w$ be a general point of $H_U$. A point of the fibre outside $\phi(\mathcal M_\Gamma)$ lies on
some $D_{U'}$ (Proposition~\ref{prop:toric}(b)), and then $w\in H_{U'}$; as $H_U\not\subseteq H_{U'}$
for $U'\ne U$ (U3), it lies on $D_U$ and on no other boundary divisor. By
Proposition~\ref{prop:toric}(c), $\overline W|_{D_U\cap V_\Gamma}$ is finite of degree $\kappa_U$ onto
$H_U$, so over a general $w$ it has $\kappa_U$ points, at which it is étale. Near such a point use
the chart of Proposition~\ref{prop:toric}(b): $s=\theta_{u_0}/\theta_{v_0}$ is a local equation of
$D_U$, the ratios within the blocks are coordinates $y$ along $D_U$, and for $i\in U$, $j\notin U$,
$\theta_i/\theta_j=s\,\rho_{ij}(y)$ with $\rho_{ij}$ a Laurent monomial in $y$, distinct for distinct
pairs. So
\[
\overline W^*\ell_U=-\sum_{i\in U,\,j\notin U,\,ij\in\Gamma}m_{ij}\,\frac{\theta_i}{\theta_i+\theta_j}=-s\,g,\qquad
g|_{s=0}=\sum_{i\in U,\,j\notin U,\,ij\in\Gamma}m_{ij}\,\rho_{ij}(y),
\]
a Laurent polynomial with positive coefficients in the torus coordinates of the open orbit $O_U$ of
$D_U$, so not identically
zero there. The points
of $D_U$ over $w$ are in $O_U$, as the other orbits of $D_U$ lie on other
divisors $D_{U'}$ and $w$ is on no other $H_{U'}$. The zero set of $g|_{s=0}$ in $O_U\cap V_\Gamma$ is empty
or of dimension $n-3$, and we take $w$ outside its image as well. In the coordinates $(s,y)$ and $(\ell_U,w')$, with $w'$ coordinates on $H_U$, the
differential of $\overline W$ at the point is block triangular with diagonal blocks $-g\ne0$ and the
differential of $\overline W|_{D_U}$, which is invertible. So $\overline W$ is étale there and each of
the $\kappa_U$ points has multiplicity one. The other points of the fibre lie in $\phi(\mathcal
M_\Gamma)$, and their total length is $\beta(\Gamma)-\kappa_U$ by flatness.
\end{proof}

In the language of real root classification, the \emph{nonproperness set} of a parametric system
is the set of parameter values near which the solution set is not proper over the parameters
\cite{LR}, as recalled in \cite{TXZ}, where it is computed for likelihood equations with a block
order, as in Section~\ref{sec:comp}. Theorem~\ref{thm:finite} says that the score equations written
in the edge coordinates have empty nonproperness set. In the rates, for the round robin, it is the
union of the hyperplanes $H_U$: over a compact set of score vectors off these hyperplanes the
preimage in $V_n$ is compact and avoids the boundary, which maps into $\bigcup_UH_U$ by
Proposition~\ref{prop:perm}(c), and $\phi$ is an isomorphism of $\mathcal M_n$ onto $V_n$ minus the
boundary; over a general point of $H_U$, $\kappa_U\ge1$ solutions leave every compact set of
$\mathcal M_n$ by Theorem~\ref{thm:flat}.

At special points of $D_U$ the function $g$ vanishes and $\overline W^*\ell_U$ vanishes to higher
order. The count $\kappa_U$ of Theorem~\ref{thm:flat}, for facet sets and pole sets alike, is the
drop of the span of the chamber forms at a general point of $H_S$, $S\ni n$, and the rank of the
coefficient of the pole of $G$ at a general point of $H_T$, $n\notin T$ \cite[Theorems~4.8,
4.19]{CF}. Theorem~\ref{thm:boundary} explains the first coincidence.

\section{The boundary of the fibres and the corank of the Gram matrix}\label{sec:nested}

This section joins the constant matrix of Section~\ref{sec:inv} and the finite flat map of
Section~\ref{sec:finite}. Throughout, $\Gamma$ is connected with positive weights. Put
\[
Y^\circ=\Bigl\{w:\ \textstyle\sum_iw_i=m(\Gamma),\ \ell_T(w)\ne0\text{ for every pole set $T$ with $\Gamma[T^c]$ connected}\Bigr\},
\]
$X^\circ=\overline W^{-1}(Y^\circ)\subseteq V_\Gamma$ and $f=\overline W|_{X^\circ}:X^\circ\to Y^\circ$, finite and flat
(Theorem~\ref{thm:flat}). Let $D\subset X^\circ$ be the union of the $D_S\cap X^\circ$ over the facet sets
$S$, with its reduced structure and ideal sheaf $I_D$. A point of $X^\circ$ outside
$\phi(\mathcal M_\Gamma)$ lies in an orbit $O_\tau$, $\tau\ne0$, and on $D_U$ for every ray $\mathbf 1_U$ of
$\tau$ (Proposition~\ref{prop:toric}); if some such $U$ did not contain $n$, the point would map into
the pole hyperplane $H_U$. So $D$ is the whole boundary $X^\circ\setminus\phi(\mathcal M_\Gamma)$. For
$w\in Y^\circ$ let $F_w=f^{-1}(w)$ be the fibre as a scheme, and
$\Delta(w)=\beta(\Gamma)-\operatorname{rank}G(w)$, the corank of the Gram matrix, which is regular on
$Y^\circ$ by (U2). For the round robin $Y^\circ$ is the complement of the $H_T$, $n\notin T$, $X^\circ$ is
smooth and $D$ is a divisor with simple normal crossings (Proposition~\ref{prop:perm}).

\subsection{The Gram matrix presents the boundary}

Write $\Omega_0=\dlog t_1\wedge\cdots\wedge\dlog t_{n-1}$, and for bounded chambers $P,Q$
\[
\Omega_P=a_P\,\Omega_0,\qquad \iota^*\Omega_Q=b_Q\,\Omega_0,
\]
so that $a_P=\hat h_{\Omega_P}$ and $b_Q=\hat h_{\iota^*\Omega_Q}$ in the notation of (U1); let
$J=\det J_W$, so that $\overline W^*(dw_1\wedge\cdots\wedge dw_{n-1})=J\,\Omega_0$.

\begin{theorem}\label{thm:boundary}
Let $\Gamma$ be connected with positive weights, and $w\in Y^\circ$. Then
\[
\Delta(w)=\beta(\Gamma)-\operatorname{rank}G(w)=\operatorname{length}(F_w\cap D),
\]
the length of the intersection of the fibre, as a scheme, with the reduced boundary. More precisely:
the $a_P$ and $b_Q$ are regular functions on $V_\Gamma$ and the $a_P$ vanish on $D$; near every point of
$Y^\circ$ the $a_P$ are a basis of $f_*I_D$ and the $b_Q$ a basis of $f_*\mathcal O_{X^\circ}$; and
$a_Q=\sum_Rb_R\,(M^{-1}G)_{RQ}$. So
\[
0\to\mathcal O_{Y^\circ}^{\beta}\xrightarrow{\;M^{-1}G\;}\mathcal O_{Y^\circ}^{\beta}\to f_*\mathcal O_D\to0
\]
is exact, and $\det G$ generates the zeroth Fitting ideal of $f_*\mathcal O_D$.
\end{theorem}

We write the proof for any connected graph, and say where the round robin makes it simpler.

\begin{proof}
\emph{Step 1: regularity.} Let $o$ be an acyclic orientation and $U_{\sigma_o}$ the chart of
Proposition~\ref{prop:toric}(a). For an edge $i\to j$ of $o$ the ratio $\theta_i/\theta_j$ is regular
on $U_{\sigma_o}$, and $1+\theta_i/\theta_j=1/p_{ji}$ is a unit on $U_{\sigma_o}\cap V_\Gamma$. With
$t_n=1$, $\dlog(t_i+t_j)=\dlog t_j+\dlog(1+\theta_i/\theta_j)$ (and the same for the forms $1+t_i$, with
$t_n=1$), and $\dlog(1+\chi^m)=\frac{\chi^m}{1+\chi^m}\dlog\chi^m$. So each generator of
$\OSb^{\,\bullet}$ is $\sum_kc_k\dlog\chi^{m_k}$ with $(m_k)$ a basis of $M_\Z$ and $c_k$ regular on
$U_{\sigma_o}\cap V_\Gamma$, and as $\bigwedge_k\dlog\chi^{m_k}=\pm\Omega_0$, every element of
$\OSb^{\,n-1}$ is a regular function times $\Omega_0$ there. By Lemma~\ref{lem:iota}(b),
$\iota^*\Omega_Q\in\OSb^{\,n-1}$. So $a_P,b_Q\in\mathcal O(V_\Gamma)$. Positivity of $m$ is not used here.

\emph{Step 2: the $a_P$ vanish on $D$.} Let $S$ be a facet set, $K=S^c$, $j_0\in K$. In the chart of
Proposition~\ref{prop:toric}(b) take $\sigma=\theta_n/\theta_{j_0}=1/t_{j_0}$ as the local equation
of $D_S$, and $y_j=t_j/t_{j_0}$ $(j\in K)$ and $t_i$ $(i\in S\setminus\{n\})$ as the other
coordinates; let $\nu$ be the order of vanishing along $D_S$. Then $\nu(t_j)=-1$ for $j\in K$ and
$\nu(t_i)=0$ otherwise. Triangulate the closure of $P$ into simplices $\Delta$ with vertices among its
vertices; then $\Omega_P=\sum_\Delta\Omega_\Delta$ (\cite{AHBL}; \cite[(F2)]{CF}), and
$\Omega_\Delta=c_\Delta\,dt_1\wedge\cdots\wedge dt_{n-1}/\prod_{k=0}^{n-1}L_k$ with $c_\Delta$ a
constant and $L_k$ the affine forms of the $n$ facets of $\Delta$. So
$a_\Delta=\Omega_\Delta/\Omega_0=c_\Delta\prod_{i<n}t_i/\prod_kL_k$. If the linear part of $L_k$
involves some $t_j$, $j\in K$, then $\sigma L_k$ restricts on $D_S$ to a nonzero linear function of
the $y_j$ and $\nu(L_k)=-1$; otherwise $L_k$ is a nonzero affine function of the $t_i$, $i\in
S\setminus\{n\}$, and $\nu(L_k)=0$. Any $n-1$ of the linear parts are independent, so at most
$|S|-1=n-1-|K|$ of them avoid the $t_j$, $j\in K$, and at least $|K|+1$ of the $L_k$ have $\nu=-1$. So
$\nu(a_\Delta)\ge-|K|+|K|+1=1$, and $\nu(a_P)\ge1$. As $a_P$ is regular, it vanishes on $D_S\cap V_\Gamma$,
and so on $D$. Only the boundedness of $P$ is used. (For the round robin and the simplices of the
linear extensions, \cite[Proposition~2.1]{CF}, this is a count of runs: a term whose coordinates in $K$
form $r$ runs has $|K|+r$ factors with $\nu=-1$.)

\emph{Step 3: the trace pairing is regular.} Let $\mathcal A=f_*\mathcal O_{X^\circ}$, locally free of rank
$\beta=\beta(\Gamma)$ by flatness, and $\mathcal N=f_*I_D\subseteq\mathcal A$. For local sections $g$ of
$\mathcal N$ and $h$ of $\mathcal A$ put $\tau(g,h)=\operatorname{Tr}_{\C(X_\Gamma)/\C(Y)}(gh/J)$, a rational
function on $Y^\circ$. Let $Y^{\rm et}\subseteq Y^\circ$ be the dense open set of $w$ off the facet
hyperplanes over which $f$ is étale. Over $w\in Y^{\rm et}$ the fibre is $\beta$ points of
$\phi(\mathcal M_\Gamma)$ with $J\ne0$, and $\tau(g,h)(w)=\sum_{p\in F_w}g(p)h(p)/J(p)$.

We show that $\tau(g,h)$ is regular. First the ideal of $D$, on the ambient toric chart and then on
the open set. Let $x\in X^\circ$ lie in the orbit $O_\tau$ of $X_\Gamma$, and let $U_\tau\subseteq X_\Gamma$ be
the affine toric chart of $\tau$. The torus-invariant prime divisors of $X_\Gamma$ that meet $U_\tau$
are the $D_u$ for the rays $u$ of $\tau$, and the ideal of their reduced union $D_\tau$ in $\C[U_\tau]$
is torus invariant, so spanned by monomials: it is spanned by the $\chi^m$,
$m\in\tau^\vee\cap M_\Z$, with $\langle m,u\rangle\ge1$ for every ray generator $u$ of $\tau$. Now
restrict to the open set $U_\tau\cap X^\circ$. The point $x$ lies on $D_u$ for every ray $u$ of $\tau$,
and does not map into a pole hyperplane, so every ray of $\tau$ is a facet set; hence $D\cap U_\tau$ is
$D_\tau\cap X^\circ$, and $I_D$ there is the restriction of the monomial ideal. Let
$\pi:\widetilde X\to X_\Gamma$ be a toric resolution, from a smooth refinement of $\Sigma_\Gamma$
\cite[Section~11.1]{CLS}; $\pi^{-1}(U_\tau)$ is covered by the charts of the smooth cones
$\tau'\subseteq\tau$ of the refinement. Let $\tau'$ have dimension $k$ and ray generators
$v_1,\dots,v_k$; extend them to a basis $v_1,\dots,v_{n-1}$ of the lattice $\Z^n/\Z\mathbf 1$ and let
$m_1,\dots,m_{n-1}$ be the dual basis of $M_\Z$. The chart of $\tau'$ is $\C^k\times(\C^*)^{n-1-k}$ with
coordinates $z_l=\chi^{m_l}$, the last $n-1-k$ of them invertible torus coordinates when $\tau'$ is not
full dimensional. There $\Omega_0=\pm\,dz_1\wedge\cdots\wedge dz_{n-1}/(z_1\cdots z_{n-1})$ and
$\chi^m=\prod_{l=1}^{n-1}z_l^{\langle m,v_l\rangle}$, where $\langle m,v_l\rangle\ge1$ for $l\le k$, as
$v_l$ is a nonzero nonnegative combination of the ray generators of $\tau$, and $z_l$ is a unit for
$l>k$. So $\pi^*(\chi^m\Omega_0)$ is holomorphic for every such monomial, and $\pi^*(g\,\Omega_0)$ is a
holomorphic top form for every local section $g$ of $I_D$. (A point of $X^\circ$ off $D$ lies in $\phi(\mathcal M_\Gamma)$, inside the torus:
there $\tau=0$, $\pi$ is an isomorphism and $\Omega_0$ is holomorphic.) (For the round robin $X^\circ$ is smooth, $\pi$ is the identity, and this is
$I_D\,\Omega_0=\omega_{X^\circ}$ in the coordinates of Proposition~\ref{prop:perm}(a).) Let $K$ be a
compact subset of $Y^\circ$ over which $g$, $h$ are defined. On $K\cap Y^{\rm et}$,
$|\tau(g,h)|^2\le\beta\sum_p|gh/J|^2(p)$, and the change of variables $w=W(u)$, whose real Jacobian is
$|J|^2$, gives
\[
\int_{K\cap Y^{\rm et}}\sum_{p\in F_w}\Bigl|\frac{gh}{J}(p)\Bigr|^2dV(w)
=\int_{f^{-1}(K\cap Y^{\rm et})}|gh|^2\,dV(u)
\le c\int_{\pi^{-1}f^{-1}(K)}\bigl|\pi^*(gh\,\Omega_0)\wedge\overline{\pi^*(gh\,\Omega_0)}\bigr|<\infty,
\]
since $f$ and $\pi$ are proper and the form is holomorphic. A rational function with a pole along a
prime divisor of $Y^\circ$ is not square integrable near a general point of it, as
$\int_{|z|<\epsilon}|z|^{-2e}=\infty$ for $e\ge1$. So $\tau(g,h)$ has no pole in codimension one, and is
regular on the smooth $Y^\circ$ \cite[Theorem~11.5]{Mat}.

\emph{Step 4: the pairings are constant.} On $Y^{\rm et}$ the hypothesis of (U1) holds, and (U1) with
$x=\Omega_P$ and $y=\iota^*\Omega_Q$ or $y=\Omega_Q$ gives
\[
\tau(a_P,b_Q)=(-1)^{n-1}M_{PQ},\qquad\tau(a_P,a_Q)=(-1)^{n-1}G_{PQ}(w).
\]
Both sides are regular on $Y^\circ$ (Step 3, (U2)), so the identities hold on all of $Y^\circ$,
ramified points included; the first is constant and invertible by Theorem~\ref{thm:M}.

\emph{Step 5: bases.} Let $w_0\in Y^\circ$ and $\mathfrak m$ its maximal ideal. If
$\sum_Qc_Qb_Q\in\mathfrak m\mathcal A_{w_0}$ with constants $c_Q$, then
$\sum_Qc_Q\tau(a_P,b_Q)\in\mathfrak m$ for every $P$, as $\tau$ is bilinear over the regular functions;
so $Mc=0$ and $c=0$. Thus the $b_Q$ are independent in $\mathcal A\otimes k(w_0)$, which has dimension
$\beta$, and by Nakayama's lemma they are a basis of $\mathcal A$ near $w_0$. If $g\in\mathcal N_{w_0}$,
put $g'=g-\sum_{P,Q}\tau(g,b_Q)\,((-1)^{n-1}M^{-1})_{QP}\,a_P$; then $\tau(g',b_Q)=0$ for all $Q$, hence
$\operatorname{Tr}(g'h/J)=0$ for every $h$ in $\mathcal A_{w_0}$ and so in $\C(X_\Gamma)$, and $g'=0$, the
trace form of a separable field extension being nondegenerate. So the $a_P$ generate $\mathcal N_{w_0}$,
and they are independent because $(\tau(a_P,b_Q))$ is invertible.

\emph{Step 6: the presentation.} Write $a_Q=\sum_RC_{RQ}b_R$ with $C$ regular. Pairing with $a_P$ gives
$(-1)^{n-1}G=(-1)^{n-1}MC$, so $C=M^{-1}G$. As $f$ is affine, $0\to\mathcal N\to\mathcal A\to
f_*\mathcal O_D\to0$ is exact; in the bases of Step 5 the first map is $C$. Tensoring with $k(w)$ is
right exact, and $(f_*\mathcal O_D)\otimes k(w)$ is the ring of $F_w\cap D$, as $f$ is affine. So
$\operatorname{length}(F_w\cap D)=\beta-\operatorname{rank}C(w)=\beta-\operatorname{rank}G(w)$.
\end{proof}

Where the hypotheses enter: positivity of the weights gives finiteness and the degree $\beta(\Gamma)$
(Theorem~\ref{thm:finite}), the constant invertible $M$ (Theorem~\ref{thm:M}), the denominators (U2)
and the trace formula (U1); flatness comes from Proposition~\ref{prop:toric}, for the round robin from
Proposition~\ref{prop:perm}; smoothness of $X^\circ$ and normal crossings are not needed, and only
simplify Step 3. The pairing $\tau:\mathcal N\times\mathcal A\to\mathcal O_{Y^\circ}$ is perfect, with matrix
$\pm M$ in the bases of Step 5; for the round robin, where $\mathcal N\Omega_0=f_*\omega_{X^\circ}$, this is
duality for the finite flat map $f$, obtained here directly. At a general point of a facet hyperplane
$H_S$ the theorem gives $\Delta=\kappa_S$ by Theorem~\ref{thm:flat}, which is \cite[Theorem~4.8]{CF}
again, and the Fitting ideal recovers the exponents $\kappa_S$ of (U2).

Varchenko \cite{Var11} studies results of this kind for weighted arrangements with nonzero
weights: the contravariant form on singular vectors is identified, on the local algebra of each isolated
critical point in the complement, with the residue form up to the sign $(-1)^k$, and the sum of the Milnor
numbers of the critical points is at most its rank; this is \cite[Theorem~8.11, Corollary~8.15]{Var11} for
arrangements with normal crossings and \cite[Theorem~9.13(i), Corollary~9.15]{Var11} without that hypothesis.
Those statements concern the critical points in the complement. They do not identify the form with the
Gram matrix of the chamber forms, and they do not describe what the form presents at the boundary of a
compactification. Here the solutions in $\mathcal M_\Gamma$
have total multiplicity $\beta$ minus the length of the part of $F_w$ on $D$, at most
$\operatorname{rank}G(w)=\beta-\operatorname{length}(F_w\cap D)$; the next example shows that the
inequality can be strict. For scaled toric models, Goertz, Sturmfels and Telen \cite[Section~2]{GST}
describe the solutions on a boundary orbit as those of the problem of the face, as in
Proposition~\ref{prop:toric}(c).

\begin{example}\label{ex:three}
The intersection with $D$ cannot be replaced by the part of the fibre supported on $D$. For three
items with $m_{12}=3$, $m_{13}=1$, $m_{23}=2$ and $w_0=(-2,8,0)$, a point of $H_{\{3\}}$ on no other
$H_U$, in the chart $\theta=(x,1,s)$ the fibre near $s=0$ is cut out by $3x(x+s)+x(x+1)+2(x+1)(x+s)$ and
$s(1+2x+3s)$. Both factors of the second vanish at $(x,s)=(-\frac12,0)$, the one point of the fibre on
$D_{\{3\}}$, where the fibre has length $2$; $F_{w_0}\cap D_{\{3\}}$ has length $1$; one further
solution lies in $\mathcal M_3$; and $\operatorname{rank}G(w_0)=2$, so $\Delta(w_0)=1$, as the
theorem says. Here the function $g$ of the proof of Theorem~\ref{thm:flat} vanishes at the boundary
point, so $w_0$ is not general in $H_{\{3\}}$. At $w=(\frac52,\frac72,0)$, on the same hyperplane, the
boundary point is simple and $\Delta=1$ again (Section~\ref{sec:comp}). Here the corank equals the
number of boundary points of the fibre; in Example~\ref{ex:fourcycle} it differs from that number too.
\end{example}

\subsection{Nested facet hyperplanes}

For a chain $C=(S_1\subset\cdots\subset S_k)$ of facet sets put
$\kappa(C)=\beta(\Gamma[S_1])\,\beta(\Gamma[S_2\setminus S_1])\cdots\beta(\Gamma[S_k^c])$, so that
$\kappa((S))=\kappa_S$, and for the round robin let $B(C)$ be the ordered set partition with
$B_1\cup\cdots\cup B_j=S_j$ (Proposition~\ref{prop:perm}(b)). In computations on four and five items
\cite[Remark~4.21]{CF} observed that, at a point $w_0$ where the sets $U\in\cC$ with $\ell_U(w_0)=0$
are exactly the members of a family $R$ of facet sets (so that no $\ell_U$ of a pole set or of an
open set vanishes),
\begin{equation}\label{eq:nested}
\Delta(w_0)=\sum_{C}(-1)^{|C|-1}\kappa(C),
\end{equation}
the sum over the nonempty chains $C$ in $R$; for pairwise incomparable families this is
\cite[Theorem~1.4]{CF}, under the same hypothesis. For the round robin, which has no open sets, the
hypothesis says only that no $\ell_T$ of a pole set vanishes. The reading of $\Delta(w_0)$ as the
drop of the span of the chamber forms at $w_0$ uses \cite[Theorem~4.2]{CF} in general and
\cite[Proposition~4.1]{CF} when some item or edge lies in no member of $R$; below $\Delta$ is the
corank.

The proof for the round robin rests on a lemma on lengths in Cohen--Macaulay local rings. Its
hypothesis, that the ideal of the boundary be a product of one parameter factor for each divisor, is
what fails at the singular point of Example~\ref{ex:fourcycle} below.

For an ideal $\mathfrak a$ of finite colength in a local ring $R$ write $\lambda(R/\mathfrak a)$ for the length.

\begin{lemma}\label{lem:length}
Let $R$ be a Cohen--Macaulay local ring of dimension $k\ge1$ and $x_1,\dots,x_k,g_1,\dots,g_k\in R$
such that $x_1g_1,\dots,x_kg_k$ is a system of parameters. Put $I=(x_1g_1,\dots,x_kg_k)$ and
$x_J=(x_j:j\in J)$ for $J\subseteq[k]$. Then
\[
\lambda\bigl(R/(I+(x_1\cdots x_k))\bigr)=\sum_{\emptyset\ne J\subseteq[k]}(-1)^{|J|-1}\,\lambda\bigl(R/(I+x_J)\bigr).
\]
\end{lemma}

\begin{proof}
We use two standard facts: in a Cohen--Macaulay local ring a system of parameters is a regular
sequence in any order \cite[Theorem~17.4 and the corollary to Theorem~16.3]{Mat}, and the quotient
by part of one is Cohen--Macaulay of the complementary dimension \cite[Theorems~17.3(ii),
17.4]{Mat}.

\emph{Splitting a parameter.} Let $u,v\in R$ and $z=(z_2,\dots,z_k)$ with $R/(uv,z)$ of finite length.
Then
\[
\lambda(R/(uv,z))=\lambda(R/(u,z))+\lambda(R/(v,z)),\qquad (uv,z):u=(v,z).
\]
If $(uv,z)=R$ both claims are clear. Otherwise $(uv,z)$ is primary to the maximal ideal and generated by
$k$ elements, so it is a system of parameters; $\bar R=R/(z)$ is Cohen--Macaulay of dimension one, and
$u$, $v$ are units or parameters of $\bar R$, hence non-zero-divisors on it. If $ua\in uv\bar R$ then
$u(a-vb)=0$ and $a\in v\bar R$, which is the colon identity, and multiplication by $u$ gives an exact
sequence $0\to\bar R/v\bar R\to\bar R/uv\bar R\to\bar R/u\bar R\to0$, which gives the lengths.

\emph{Expansion.} For $L\subseteq[k]$ let $y^L=(y_1,\dots,y_k)$ with $y_i=x_i$ for $i\in L$ and $y_i=g_i$
for $i\notin L$. An ideal generated by one of $x_i$, $g_i$, $x_ig_i$ for each $i$ contains $I$, so it has
finite colength; in particular each $(y^L)$ is the unit ideal or a system of parameters. Splitting the
generators $x_ig_i$ one at a time,
\[
\lambda(R/I)=\sum_{L\subseteq[k]}\lambda(R/(y^L)),\qquad
\lambda(R/(I+x_J))=\sum_{L\supseteq J}\lambda(R/(y^L)),
\]
the second because $I+x_J$ is generated by the $x_j$, $j\in J$, and the $x_ig_i$, $i\notin J$.

\emph{The colon ideal.} With $X=x_1\cdots x_k$, $I:X=(g_1,\dots,g_k)$. Indeed $(\mathfrak a:bc)=((\mathfrak
a:b):c)$, and the colon identity above gives in turn $I:x_1=(g_1,x_2g_2,\dots,x_kg_k)$,
$(g_1,x_2g_2,\dots):x_2=(g_1,g_2,x_3g_3,\dots)$, and so on; each step applies to an ideal of finite
colength.

\emph{The count.} Multiplication by $X$ gives an exact sequence $0\to R/(I:X)\to R/I\to R/(I+XR)\to0$, so
$\lambda(R/(I+XR))=\lambda(R/I)-\lambda(R/(y^\emptyset))=\sum_{L\ne\emptyset}\lambda(R/(y^L))$. The right
side of the lemma is $\sum_L\lambda(R/(y^L))\sum_{\emptyset\ne J\subseteq L}(-1)^{|J|-1}$, and the inner
sum is $1$ for $L\ne\emptyset$ and $0$ for $L=\emptyset$.
\end{proof}

A unit $g_i$ is allowed: then every term with $y_i=g_i$ is $0$.

\begin{proposition}\label{prop:alt}
For the round robin with positive weights, let $w_0\in Y^\circ$ and $\mathcal F=F_{w_0}$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item For each chain $C$ of facet sets $S$ with $\ell_S(w_0)=0$, $\mathcal F\cap\overline{O_{B(C)}}$ has
length $\kappa(C)$; and $D_S\cap D_{S'}=\emptyset$ for incomparable $S,S'$.
\item $\Delta(w_0)$ is also the corank of $G^{-1}$ at $w_0^\vee$, a point on the pole hyperplanes
$H_{S^c}$ with $\ell_S(w_0)=0$, where $G^{-1}$ is regular.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $\overline{O_{B(C)}}\cap V_n$ is the product of the varieties of the round robins on the blocks,
and $\overline W$ on it is the product of their score maps, shifted (Proposition~\ref{prop:perm}(c)).
Each is finite and flat of degree the ordered Bell number of the block (Theorem~\ref{thm:flat}, or
a point when the block is a single item), so the product is finite and flat of degree $\kappa(C)$,
and its fibre over any point of its image has length $\kappa(C)$; $w_0$ lies in the image
$\bigcap_{S\in C}H_S$. That fibre is $\mathcal F\cap\overline{O_{B(C)}}$. Incomparable sets span no
cone of the braid fan. (b) By Corollary~\ref{cor:exchange}, $G(w_0)=M\,G(w_0^\vee)^{-1}M$ with $M$
constant and invertible, and $\ell_S(w_0)=\ell_{S^c}(w_0^\vee)$.
\end{proof}

\begin{theorem}\label{thm:nested}
For the round robin with positive weights, let $w_0$ be a score vector with $\ell_T(w_0)\ne0$ for
every pole set $T$, and $R$ the family of facet sets $S$ with $\ell_S(w_0)=0$. Then \eqref{eq:nested}
holds. No genericity of $w_0$ in $\bigcap_{S\in R}H_S$ is assumed.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:boundary}, $\Delta(w_0)=\operatorname{length}(\mathcal F\cap D)$, $\mathcal F=F_{w_0}$.
Let $p$ be a point of $\mathcal F\cap D$. A divisor $D_S$ through $p$ has $w_0\in H_S$, so $S\in R$, and
the divisors through $p$ meet, so they form a chain $S_1\subset\cdots\subset S_k$
(Proposition~\ref{prop:perm}(b)). In the chart of an ordering refining $B(S_1\subset\cdots\subset S_k)$
they are coordinate hyperplanes $x_i=0$ of the regular local ring $\mathcal O=\mathcal O_{X^\circ,p}$
of dimension $n-1$, and near $p$, $I_D=(x_1\cdots x_k)$ and $D_{S_{j_1}}\cap\cdots\cap D_{S_{j_r}}$, as a
scheme, is the reduced orbit closure $\overline{O_{B(C)}}$ of the subchain $C=(S_{j_1},\dots,S_{j_r})$
\cite[Theorem~3.2.6]{CLS}. Each $\overline W^*\ell_{S_i}$ vanishes on $D_{S_i}$, so
$\overline W^*\ell_{S_i}=x_ig_i$ with $g_i\in\mathcal O$. The linear parts of $\ell_{S_1},\dots,\ell_{S_k}$
are independent on the space of score vectors (minus the indicator vectors of a strict chain, modulo
$\mathbf 1$), so they extend to affine coordinates $\ell_{S_1},\dots,\ell_{S_k},\lambda_{k+1},\dots,
\lambda_{n-1}$ vanishing at $w_0$. Their pullbacks generate the ideal of $\mathcal F$ in $\mathcal O$,
which is primary to the maximal ideal as $f$ is finite; so they are a system of parameters of
$\mathcal O$, the quotient $R'=\mathcal O/(\overline W^*\lambda_{k+1},\dots,\overline W^*\lambda_{n-1})$ is
Cohen--Macaulay of dimension $k$ \cite[Theorems~17.3(ii), 17.4]{Mat}, and $x_1g_1,\dots,x_kg_k$ is a system of
parameters of $R'$. Lemma~\ref{lem:length} in $R'$ gives
\[
\operatorname{length}_p(\mathcal F\cap D)=\sum_{\emptyset\ne C\subseteq\{S_1,\dots,S_k\}}(-1)^{|C|-1}
\operatorname{length}_p\bigl(\mathcal F\cap\overline{O_{B(C)}}\bigr).
\]
Summing over $p$: for a chain $C$ in $R$ the points of $\mathcal F\cap\overline{O_{B(C)}}$ are the
points of $\mathcal F\cap D$ whose chain contains $C$, so
$\operatorname{length}(\mathcal F\cap D)=\sum_C(-1)^{|C|-1}\operatorname{length}(\mathcal
F\cap\overline{O_{B(C)}})=\sum_C(-1)^{|C|-1}\kappa(C)$ by Proposition~\ref{prop:alt}(a).
\end{proof}

For the round robin the theorem gives the upper bound $\Delta\le K$ of \cite[Theorem~1.4]{CF}
again: the right side of \eqref{eq:nested} is the length of a union, at most the sum $K$ of the
lengths of the $\mathcal F\cap D_S$. The lower bound $\lceil K/L\rceil\le\Delta$ of that theorem is
not rederived here. In Example~\ref{ex:three} both sides are $1$ at a fibre that is not reduced at
the boundary.

Theorem~\ref{thm:boundary} holds for every connected graph; \eqref{eq:nested} is proved here only for
the round robin. For a graph that is not complete, Lemma~\ref{lem:length} applies in the same way at
the fibre points where $X^\circ$ is smooth and $D$ has normal crossings, and gives the local length of
$\mathcal F\cap D$ as the alternating sum of the lengths of $\mathcal F$ on the intersections of the
divisors through the point. Those divisors need not form a chain, so this is not \eqref{eq:nested}:
for the star with centre $4$, leaves $1,2,3$ and all weights $1$, the score map is an affine
isomorphism, the one point of the fibre over $w=(1,1,\frac12,\frac12)$ lies on $D_{\{1,3,4\}}$ and
$D_{\{2,3,4\}}$, and $\Delta(w)=1$, while the two chains of one set give $2$. This does not contradict
\cite[Theorem~1.4]{CF}. On $D_{\{1,3,4\}}\cap D_{\{2,3,4\}}$ items $3$ and $4$ lose every comparison
with the rest, so $w$ also lies on $H_{\{3,4\}}$; and $\{3,4\}$ is an open set, as removing it
separates $1$ from $2$, so that theorem and the observation above exclude this point. We do not know
whether \eqref{eq:nested} holds for other graphs at the points where no $\ell_U$ of an open set
vanishes. At the points of $D$ where $X^\circ$ is singular, the prime divisors through the point need
not have local equations, so the ideal of $D$, even where it is principal as in
Example~\ref{ex:fourcycle}, is not a product of one parameter factor for each divisor, and
Lemma~\ref{lem:length} does not apply as stated.

\begin{example}\label{ex:fourcycle}
Let $\Gamma$ be the $4$-cycle $1,2,3,4$ with all weights $1$, and $w_0=(1,2,1,0)$, the vertex of the
polytope of scores at which item $2$ wins and item $4$ loses all its comparisons. It lies on the facet hyperplanes of
$\{4\}$, $\{1,4\}$, $\{3,4\}$, $\{1,3,4\}$ and on no other $H_U$. With $p_{ij}$ the probability that $i$
beats $j$, the score equations give $p_{12}=p_{41}=a$ and $p_{32}=p_{43}=-a$, and the relation
$p_{12}p_{23}p_{34}p_{41}=p_{21}p_{32}p_{43}p_{14}$ of the cycle becomes $a^2(1+a)^2=a^2(1-a)^2$, that
is $4a^3=0$. So the whole fibre is one point, with ring $\C[a]/(a^3)$: the torus-fixed point of the
orientation $4\to1\to2$, $4\to3\to2$, a singular point of $X_\Gamma$, on the four divisors $D_{\{4\}}$, $D_{\{1,4\}}$,
$D_{\{3,4\}}$, $D_{\{1,3,4\}}$. Its chart has the coordinates $x=\theta_1/\theta_2$,
$y=\theta_4/\theta_1$, $z=\theta_3/\theta_2$, $u=\theta_4/\theta_3$ with $xy=zu$; the four divisors
are $(y,u)$, $(x,u)$, $(y,z)$, $(x,z)$, and the ideal of $D$ is generated by the one monomial $xy$.
On the fibre $x$, $y$ are $a$ and $z$, $u$ are $-a$, up to units. So $F_{w_0}\cap D$ has ring
$\C[a]/(a^2)$, of length $2$, the corank of $G(w_0)$, as Theorem~\ref{thm:boundary} says; but the
fibre meets each divisor, and each intersection of several of them, in length $1$, and
inclusion--exclusion over all sets of the four divisors gives $4-6+4-1=1$. So at a singular point
of $X_\Gamma$ the expression obtained by putting the intersections of the prime divisors through the
point into the alternating sum of Lemma~\ref{lem:length} can differ from the corank; the lemma, which
asks for a product of parameter factors, is not contradicted. The chain sum on the right of
\eqref{eq:nested} gives $2$ here, equal to $\Delta=2$; the $4$-cycle has no open sets.
\end{example}

\subsection{The signature of the Gram matrix}\label{sec:signature}
By \cite[Proposition~3.4]{CF} every $\ell_U$ is $\le0$ on the polytope of scores
$Z_{\Gamma,m}=\sum_{ij}m_{ij}[e_i,e_j]$, of dimension $n-1$, and some of these inequalities cut it out; a
nonconstant affine function $\le0$ on a convex body is $<0$ inside, so the interior of $Z_{\Gamma,m}$ is
\[
Z^\circ=\Bigl\{w\in\R^n:\ \textstyle\sum_iw_i=m(\Gamma),\ \ell_U(w)<0\ \text{for every }\emptyset\ne U\subsetneq[n]\Bigr\},
\]
the set of score vectors of positive strengths \cite[Theorem~1.2(b)]{G}. It contains the centre
$w_c$ (Corollary~\ref{cor:Gtilde}).

\begin{theorem}\label{thm:signature}
Let $\Gamma$ be connected with positive weights. For every $w\in Z^\circ$ the matrix $G(w)$ is real,
symmetric and invertible, with
\[
\tfrac12\bigl(\beta(\Gamma)+(-1)^{n-1}\bigr)\ \text{positive and}\ \ \tfrac12\bigl(\beta(\Gamma)-(-1)^{n-1}\bigr)\ \text{negative eigenvalues.}
\]
Equivalently, $\operatorname{tr}\widetilde G(w_c)=\operatorname{tr}\bigl(M^{-1}G(w_c)\bigr)=(-1)^{n-1}$. In
particular $\beta(\Gamma)$ is odd.
\end{theorem}

\begin{proof}
\emph{The signature is constant on $Z^\circ$.} $Z^\circ$ is convex and meets no $H_U$, so by (U2)
$G$ is regular and invertible on it; it is real and symmetric there, and no eigenvalue crosses $0$. So it suffices to find the
signature at $w_c$, where by Corollary~\ref{cor:Gtilde} it is the signature of the real symmetric
involution $\widetilde G(w_c)$: if $p$ and $q$ are the multiplicities of its eigenvalues $1$ and $-1$,
then $p+q=\beta$ and $p-q=\operatorname{tr}\widetilde G(w_c)=\operatorname{tr}(M^{-1}G(w_c))$.

\emph{Inversion acts on the fibre algebra.} As $w_c$ lies on no $H_U$, the fibre $F=F_{w_c}$ meets no
$D_U$ (Proposition~\ref{prop:toric}(c)), so it lies in $\phi(\mathcal M_\Gamma)$, which we identify with
$\mathcal M_\Gamma$, and it is the subscheme cut out there by the $W_i-\frac12\deg_m(i)$. By
Lemma~\ref{lem:iota}(a), $\iota^*(W_i-\frac12\deg_m(i))=-(W_i-\frac12\deg_m(i))$, so $\iota$ maps $F$ to
itself and $f\mapsto f\circ\iota$ is an automorphism $\iota^*$ of the ring $A$ of $F$, of dimension
$\beta$ (Theorem~\ref{thm:flat}). By Theorem~\ref{thm:boundary} at $w_c\in Y^\circ$, the restrictions of
the $b_Q$ to $F$ are a basis of $A$, and $a_Q=\sum_Rb_R\,(M^{-1}G(w_c))_{RQ}$ in $A$. Since
$\iota^*\dlog t_i=-\dlog t_i$, $\iota^*\Omega_0=(-1)^{n-1}\Omega_0$; applying $\iota^*$ to
$\iota^*\Omega_Q=b_Q\Omega_0$ and using $\iota^2=1$ gives $\Omega_Q=(-1)^{n-1}(b_Q\circ\iota)\,\Omega_0$, that
is, $b_Q\circ\iota=(-1)^{n-1}a_Q$. So the matrix of $\iota^*$ in the basis $(b_Q)$ is
$(-1)^{n-1}M^{-1}G(w_c)$, and $\operatorname{tr}\iota^*=(-1)^{n-1}\operatorname{tr}(M^{-1}G(w_c))$.

\emph{The trace of $\iota^*$ is $1$.} $A$ is the product of the local rings $A_x$ at the points $x$ of $F$,
and $\iota^*$ maps $A_{\iota(x)}$ onto $A_x$. In a basis adapted to this product, a pair of points
$x\ne\iota(x)$ gives two off-diagonal blocks, and contributes $0$ to the trace, whether or not $A_x$ is
reduced. A fixed point of $\iota$ in $\mathcal M_\Gamma$ has every $t_i=\pm1$; since $t_i+t_j\ne0$ for
$ij\in\Gamma$ and $t_n=1$, the signs agree along edges, and $\Gamma$ is connected, so the only fixed point
is $\mathbf 1=(1,\dots,1)$, which lies on $F$ as $W_i(\mathbf 1)=\frac12\deg_m(i)$. At $\mathbf 1$,
$\partial W_i/\partial u_j=-m_{ij}/4$ for $j\sim i$ and $\deg_m(i)/4$ for $j=i$: $J_W(\mathbf 1)$ is a quarter of
the weighted Laplacian of $\Gamma$ with the row and column of $n$ removed, which is nonsingular as
$\Gamma$ is connected. So $\mathbf 1$ is a simple point of $F$, $A_{\mathbf 1}=\C$, and $\iota^*$ is the
identity on it. Hence $\operatorname{tr}\iota^*=1$ and $\operatorname{tr}(M^{-1}G(w_c))=(-1)^{n-1}$, which
gives $p$ and $q$. The same count gives $\beta=1+2k$, with $k$ the sum of the lengths of
the local rings at one point of each pair.
\end{proof}

\begin{corollary}\label{cor:signedcount}
Let $w$ be a real score vector on no hyperplane $H_U$ at which the score equations have $\beta(\Gamma)$
distinct nondegenerate solutions in $\mathcal M_\Gamma$, and let $(p,q)$ be the signature of $G(w)$. Then
\[
\sum_{x\ \mathrm{real}}\operatorname{sgn}\det J_W(x)=(-1)^{n-1}(p-q),
\]
the sum over the real solutions $x\in\mathcal M_\Gamma$, whatever the signs of their coordinates, with
$J_W=(t_j\,\partial W_i/\partial t_j)_{i,j<n}$ the Jacobian in logarithmic coordinates, at a real solution
the coordinates $\log|t_j|$; it is real
at every real solution. For $w\in Z^\circ$ the right side is $1$. The positive solution counts $+1$,
since there $J_W$ is the weighted Laplacian with weights $m_{ij}\theta_i\theta_j/(\theta_i+\theta_j)^2>0$
and the row and column of $n$ removed; so inside the polytope the other real solutions cancel in pairs
of opposite signs.
\end{corollary}

\begin{proof}
By (U1) with $x=\Omega_P$, $y=\Omega_Q$,
$G=(-1)^{n-1}A^T\operatorname{diag}(1/\det J_W(x))A$, where $A=(a_P(x))_{x,P}$ is the $\beta\times\beta$
matrix of values at the solutions. By (U2), $\det G(w)\ne0$, so $A$ is invertible. The chamber forms
have real coefficients, so $a_P(\bar x)=\overline{a_P(x)}$ and $\det J_W(\bar x)=\overline{\det J_W(x)}$.
For $c\in\R^\beta$ and $f=\sum_Pc_Pa_P$, the map $c\mapsto(f(x))_x$ is injective, so onto the
$z\in\C^\beta$ with $z_{\bar x}=\overline{z_x}$, of real dimension $\beta$; and
\[
(-1)^{n-1}c^TG(w)c=\sum_{x\ \mathrm{real}}\frac{f(x)^2}{\det J_W(x)}+\sum_{\{x,\bar x\},\ x\ne\bar x}2\operatorname{Re}\frac{f(x)^2}{\det J_W(x)} .
\]
A form $z\mapsto2\operatorname{Re}(\lambda z^2)$ on $\C=\R^2$ with $\lambda\ne0$ has signature $(1,1)$. So
the form $c\mapsto(-1)^{n-1}c^TG(w)c$ has as many more positive than negative eigenvalues as
$\sum_{x\ \mathrm{real}}\operatorname{sgn}\det J_W(x)$, and multiplying by $(-1)^{n-1}$ gives the claim. This is Hermite's count of real roots by
the signature of a trace form \cite[Section~4.6]{BPR}, \cite[Lecture~16, Theorem~2]{Parrilo}, with the weight there a
polynomial that agrees with $1/\det J_W$ at the $\beta$ solutions. For $w\in Z^\circ$ use
Theorem~\ref{thm:signature}.
\end{proof}

\begin{example}\label{ex:threereal}
Inside the polytope there can be real solutions besides the positive one. For three items with
$m_{12}=1$, $m_{13}=10$, $m_{23}=100$ and $w=(5,98,8)\in Z^\circ$, the three solutions are real:
the positive one, $t\approx(0.98832,\,32.663)$, and $t\approx(-1.2843,\,1.3163)$ and
$t\approx(-8.3707,\,9.6875)$, at which $\det J_W$ is positive and negative respectively; $G(w)$ has signature
$(2,1)$.

Three is not a bound. Let $\Gamma$ be $K_4$ without the edge $12$, with $m_{13}=m_{23}=\frac12$,
$m_{14}=m_{24}=5$, $m_{34}=100$, and $w=(\frac52,\frac52,98,8)\in Z^\circ$. The first two score equations
say that $t_1$ and $t_2$ are roots of $6x^2+(5y-4)x-5y$ with $y=t_3$. If they are the two different roots
the third equation becomes $11y^2-189y+200=0$; if they are equal it becomes $6y^3-262y^2+2233y-2499=0$,
the equation for $t_2$ in the three-item example above, whose first item the two equal items then replace. All five values of $y$ are
real, so all $\beta=7$ solutions are real, and they are simple; $\det J_W$ is positive at four of them
and negative at three.
\end{example}

\section{The coefficient of a pole}\label{sec:pole}

Nothing above uses the coefficients of the simple poles of $G$, only where the poles lie (U2). This
section computes these coefficients, a further result. It rests on a splitting of Lam's flag residues
at a flat, which we state for any matroid.

\subsection{Splitting a residue at a flat}
Here $M$ is a matroid of rank $r$ on $E$ with an orientation where needed, $A^\bullet(M)$ its
Orlik--Solomon algebra and $A(M)=A^r(M)$, as in \cite[Sections~4, 5]{Lam}. For a flat $X$ of rank
$k$ let $M|X$ be the restriction (the localization, rank $k$) and $M/X$ the contraction (rank
$r-k$). For an ordered independent set $S$ of size $r$ with $|S\cap X|=k$, let $\operatorname{sh}(S,X)$
be the sign of the permutation that moves the elements of $S\cap X$ to the front, keeping the
order within $S\cap X$ and within $S\setminus X$.

\begin{lemma}\label{lem:split}
There is a unique linear map $R_X:A(M)\to A^k(M|X)\otimes A^{r-k}(M/X)$ with
\[
R_X(e_S)=\operatorname{sh}(S,X)\;e_{S\cap X}\otimes e_{S\setminus X}\quad\text{if }|S\cap X|=k,
\qquad R_X(e_S)=0\ \text{otherwise},
\]
and for every complete flag $F_\bullet$ of $M$ with $F_k=X$,
\[
\Res_{F_\bullet}=\bigl(\Res_{F_1\subset\cdots\subset F_k}\otimes\Res_{F_{k+1}/X\subset\cdots\subset F_r/X}\bigr)\circ R_X .
\]
If $M$ comes from a real arrangement and $P$ is a tope, then $R_X\Omega_P=0$ unless $X$ is spanned by
a face of $P$, and then $R_X\Omega_P=\epsilon_X\,\Omega_{P|X}\otimes\Omega_{P/X}$, where $P|X$ is the
tope of $M|X$ containing $P$ (the tangent cone of $P$ along the face), $P/X$ is the face, as a tope
of $M/X$, and the sign $\epsilon_X$ depends on $X$ and on the orientations chosen for $M|X$ and
$M/X$, not on $P$.
\end{lemma}

\begin{proof}
Define $\tilde R_X$ on the exterior algebra by the displayed formula. For a flag through $X$, an
ordered independent $S$ generates $F_\bullet$ exactly when $S\cap X$ has $k$ elements and generates
$F_1\subset\cdots\subset F_k$ in $M|X$, and $S\setminus X$ generates $F_\bullet/X$ in $M/X$: the first
$k$ generators span $X$ and lie in it, and an independent set has at most $k$ elements in $X$. The
permutation of \cite[(5.1)]{Lam} is then the shuffle followed by the two permutations side by side,
so $r(S,F_\bullet)=\operatorname{sh}(S,X)\,r(S\cap X,F_{\le k})\,r(S\setminus X,F_\bullet/X)$, which is the
displayed identity on monomials by \cite[Lemma~5.5]{Lam}. If $\tilde x$ maps to $0$ in $A(M)$, then
$\Res_{F_\bullet}\tilde x=0$ for every flag, residues being defined on $A(M)$ \cite[Proposition~5.1,
Definition~5.2]{Lam}. So every functional $\Res_{F_{\le k}}\otimes\Res_{G_\bullet}$ vanishes on
$\tilde R_X\tilde x$. These functionals separate the points of $A^k(M|X)\otimes A^{r-k}(M/X)$ over
$\Q$: the flag residues separate the points of $A(M|X)$ and of $A(M/X)$, since the form
\eqref{eq:flagsum} built from them is nondegenerate for generic exponents \cite[Proposition~6.1]{Lam}.
So $\tilde R_X$ descends to $A(M)$, and uniqueness is the same separation.

For a tope $P$, $\Res_{F_\bullet}\Omega_P\ne0$ only on flags of faces \cite[Lemma~5.19]{Lam}; if no
face spans $X$, every residue through $X$ vanishes and $R_X\Omega_P=0$ by separation. Otherwise, by
the recursion \cite[Theorem~4.8(1)]{Lam}, as in the proof of \cite[Lemma~5.20]{Lam}, for a flag of
faces $F_{\le k}$ with $f_i\in F_i\setminus F_{i-1}$,
$\Res_{F_{\le k}}\Omega_P=\prod_iP(f_i)\,\Omega_{P/X}$ for the orientation
$\chi(e_1,\dots,e_{r-k},f_k,\dots,f_1)$ of $M/X$, and in $M|X$, of rank $k$, the same recursion gives
$\Res_{F_{\le k}}\Omega_{P|X}=\prod_iP(f_i)\,\chi_{M|X}(f_k,\dots,f_1)$. For a realizable orientation
$\chi(e,f_k,\dots,f_1)=\chi(e,b_k,\dots,b_1)\,\chi_{M|X}(f_k,\dots,f_1)\chi_{M|X}(b_k,\dots,b_1)$ for a
fixed basis $b$ of $X$, a ratio of determinants. With the orientation of $M/X$ fixed by $b$, both
sides of the claimed identity have the same residues along all flags through $X$, up to the sign
$\chi_{M|X}(b_k,\dots,b_1)$, and they are equal by separation.
\end{proof}

\begin{theorem}\label{thm:splitform}
Let $X$ be a flat with $0<\operatorname{rk}X<r$. For $x,y\in A(M)$, as rational functions of independent
exponents $(a_e)_{e\in E}$,
$a_X\langle x,y\rangle$ has no pole along $a_X=0$, and its restriction there is
\[
\bigl(a_X\langle x,y\rangle\bigr)\big|_{a_X=0}=\langle R_Xx,R_Xy\rangle_{M|X}\otimes\langle\,\cdot\,,\cdot\,\rangle_{M/X},
\]
meaning $\sum\langle u,u'\rangle_{M|X}\langle v,v'\rangle_{M/X}$ for $R_Xx=\sum u\otimes v$,
$R_Xy=\sum u'\otimes v'$, with the exponents $(a_e)_{e\in X}$ on $M|X$ and $(a_e)_{e\notin X}$ on
$M/X$, where a flat $G/X$ has exponent $a_G-a_X$.
\end{theorem}

\begin{proof}
In \eqref{eq:flagsum}, the linear forms $a_F$ of distinct flats are distinct, so $a_X$ divides the
denominator of a term exactly when $X$ is in the flag, once. Terms without $X$ vanish on
$a_X=0$ after multiplying by $a_X$. A flag through $X$ is a pair of a complete flag of $M|X$ and a
complete flag of $M/X$; its denominator after cancelling $a_X$ is
$\prod_{i<k}a_{F_i}\cdot\prod_{k<i<r}a_{F_i}$, and $a_{F_i}=a_{F_i/X}+a_X$. By
Lemma~\ref{lem:split} the product of residues splits. Summing over the two flags separately gives
the right side.
\end{proof}

For an atom $X=\{c\}$ and $x=x'\wedge e_c$ this is \cite[Lemma~6.3]{Lam}, which computes the residue of
the form at $a_c=0$ for elements divisible by $e_c$. For a tope $P$, a flat $X$ of its face lattice and
$x=y=\Omega_P$ it is the residue formula for the amplitude of a tope \cite[Theorem~17.4]{Lam}, proved there
by the same splitting of the flags through $X$; \cite[Lemma~18.4]{Lam} is the corresponding statement for
scattering forms. Theorem~\ref{thm:splitform} is the bilinear statement on all of $A(M)$, for two
different arguments, made possible by the map $R_X$. We did not find it stated in \cite{Lam} in this form.

\subsection{The coefficient of a pole of the Gram matrix}
Return to $\cA_\Gamma$ and a pole set $T$ with $C=T^c$, $\Gamma[C]$ connected, and $X=X_T=\{x_i=0,
i\in T\}$, of rank $|T|$. The localization $\cA_\Gamma|X$ consists of the $x_i$, $i\in T$, and the
edges of $\Gamma[T]$: it is $\cA_{\Gamma[T]}$ in $\C^T$, with exponents $-w_i$ and $m_e$, which sum to
$\ell_T(w)$. The contraction restricts the other hyperplanes to $X\cong\C^C$: $x_j$ and the edges of
$\Gamma[C]$ stay, and an edge $ij$ with $i\in T$, $j\in C$ becomes $x_j=0$, parallel to it
\cite[Lemma~3.3]{CF}. So $\cA_\Gamma/X$ simplifies to $\cA_{\Gamma[C]}$, with the exponents of the
score vector
\[
w^C_j=w_j-\sum_{i\in T,\ ij\in\Gamma}m_{ij}\qquad(j\in C),
\]
the scores on $C$ lowered by the comparisons won against $T$; on $H_T$ they sum to $m(\Gamma[C])$,
and $w|_T$ sums to $m(\Gamma[T])$. So on $H_T$ both pieces carry score vectors of the smaller
problems, and $H_T$ is the product of their spaces of score vectors. In the problem on $T$ no item
is normalised; its reduced algebra and pairing do not depend on which item is put at infinity
\cite[Section~3.1]{CF}. For a bounded chamber $P$ with a face spanning $X_T$, write $P|T$ for its
tangent cone along that face, a tope of $\cA_{\Gamma[T]}$, and $P/T$ for the face, a bounded chamber
of $\cD_{\Gamma[C]}$ (item $n$ normalised).

\begin{theorem}\label{thm:pole}
Let $T$ be a pole set with $\Gamma[T^c]=\Gamma[C]$ connected. Then on $H_T$, as rational functions,
\begin{align*}
\bigl(\ell_T\,G\bigr)_{PQ}\big|_{H_T}&=\big\langle R_X\Omega_P,R_X\Omega_Q\big\rangle_{T,\,w|_T}\otimes\langle\,\cdot\,,\cdot\,\rangle_{C,\,w^C}\\
&=\begin{cases}g^T_{P|T,\,Q|T}(w|_T)\;G^C_{P/T,\,Q/T}(w^C)&\text{if $X_T$ is spanned by faces of $P$ and $Q$,}\\
0&\text{otherwise,}\end{cases}
\end{align*}
where $g^T$ is the matrix of Lam's form on the topes of $\cA_{\Gamma[T]}$ and $G^C$ the Gram matrix
of the problem on $C$. In particular $(\ell_TG)|_{H_T}$ has rank at most
$\beta(\Gamma[T])\,\beta(\Gamma[C])=\kappa_T$, with equality at a general point of $H_T$.
\end{theorem}

\begin{proof}
Use the flag sum \eqref{eq:flagsum} at $a(w)$, with $x$, $y$ chamber forms. Only flags of faces
occur, and by \eqref{eq:aF} a flat $F$ spanned by a face has $a_F(a(w))=\ell_{U(F)}+c_F$, which
vanishes identically on $H_T$ only if it is a multiple of $\ell_T$; as the linear parts of $\ell_U$ and
$\ell_T$ on the space of score vectors are proportional only for $U=T$ and $U=T^c$, this happens only if $U(F)=T$
and $c_F=0$, which is $F=X_T$, or $U(F)=T^c$, which contains $n$ and is not a face of a bounded
chamber. On the right side, $w|_T$ and $w^C$ range over all score vectors of the two smaller
problems as $w$ ranges over $H_T$, so both factors are regular at a general point of $H_T$. So every term on
both sides is regular at a general point of $H_T$, the argument of Theorem~\ref{thm:splitform}
runs term by term at the specialised exponents, and Lemma~\ref{lem:split} gives the two forms of the
right side; the sign $\epsilon_X^2=1$ drops out.

For the rank, write each $R_X\Omega_P$, modulo the image of $\omega$ in each factor, in the chamber
bases of the two smaller problems over the field of rational functions on $H_T$; the pairing of
each factor kills that image (U4, applied to the smaller problems). So the matrix is
$Z^T(G^T\otimes G^C)Z$ for a matrix $Z$ with $\beta(\Gamma)$ columns, and its rank is at most
$\kappa_T$. For the lower bound, (U2) shows that $\det(\ell_TG)$ is $\ell_T^{\beta-\kappa_T}$ times a
unit of the local ring $\mathcal O$ of the generic point of $H_T$, by (U3). In a Smith form
$\ell_TG=U\operatorname{diag}(\ell_T^{e_i})V$ over the discrete valuation ring $\mathcal O$, at most
$\beta-\kappa_T$ of the $e_i$ are nonzero, so at least $\kappa_T$ are zero, and the rank of the
reduction is at least $\kappa_T$.
\end{proof}

The proof of the rank also shows that every $e_i$ is $0$ or $1$, so $G^{-1}=\ell_T(\ell_TG)^{-1}$
is regular along $H_T$: this recovers \cite[Theorem~4.19]{CF} from the factorisation and the
determinant alone, and with Corollary~\ref{cor:exchange} also \cite[Theorem~4.8]{CF}. By
Corollary~\ref{cor:exchange}(a) the coefficient of the pole of $G^{-1}$ on the hyperplane of a facet
set $S$ is $M^{-1}$ times the matrix of Theorem~\ref{thm:pole} for $T=S^c$ at $w^\vee$, times $M^{-1}$.

\begin{example}\label{ex:pole3}
For three items and $T=\{1,2\}$ the face of every bounded chamber on $X_T$ is the point $t=0$, and
the tangent cones are the three topes of $\cA_{K_2}$ on the line $t_1/t_2$ with the points
$0,-1,\infty$ removed: the intervals $(0,\infty)$, $(-\infty,-1)$, $(-1,0)$ for $(\{1,2\})$,
$(\{2\},\{1\})$, $(\{1\},\{2\})$. With item $2$ normalised in the problem on $T$, only $(-1,0)$, the
cone of $(\{1\},\{2\})$, is a bounded chamber; so the residues of the chamber forms are not, in general, the chamber forms of the
smaller problem with a fixed normalised item, and in a chamber basis of the smaller problem the
matrix $Z$ above depends on $w$. Here $(\ell_TG)|_{H_T}$ is the $3\times3$ matrix of Lam's form on
these three intervals, of rank one. For $T=\{1\}$ the tangent cones are the two half-lines of
$\cA_{K_1}$, and the coefficient is $g\,rr^T$ with $r\in\{0,\pm1\}^3$ and $g$ the pairing of the
two-item problem on $\{2,3\}$ at the lowered score.
\end{example}

\section{Computations}\label{sec:comp}

The computations were done in Python, with exact rational arithmetic and FLINT \cite{FLINT} for
linear algebra over $\Q$, mpmath \cite{mpmath} for complex Newton solves at $40$ digits, SymPy
\cite{SymPy} for small linear systems, and Singular \cite{Singular} for Gröbner bases. Each check
fixes beforehand what would count as failure, and has a control that must fail, except where it is said
that it has none. Where a single
flag term of the Gram matrix has a vanishing denominator at $w$, $G(w)$ is the constant term of the
expansion of $G(w+sv)$ at $s=0$ along a fixed line, whose terms of negative order are checked to cancel.

\emph{Theorem~\ref{thm:M} (numerical, $40$ digits).} For the round robin on four items with
weights $(m_{12},m_{13},m_{14},m_{23},m_{24},m_{34})=(5/2,4/3,1,5,1,2/3)$ and with all weights $1$, and
for $K_4$ without the edge $13$ with weights $(3/2,2/3,2,5/4,3)$ on $12,14,23,24,34$: at three score
vectors each, all $\beta$ solutions found by Newton's method, $M$ computed from the trace formula,
$\Omega_P$ against $\iota^*\Omega_Q$. In each case $M$ is the same at the three points,
symmetric, equal to the exact sum over edge flags (compared at the first point), and satisfies
$(\det M)^2=\det G(w)\det G(w^\vee)$ and $G(w^\vee)=MG(w)^{-1}M$, where the solutions at $w^\vee$ are the
inverses of those at $w$; the relative errors are below $2\times10^{-39}$, against a threshold of
$10^{-30}$ fixed beforehand, and $G$ itself varies by a relative amount of order one. For the round robin $M$ has the block pattern of Corollary~\ref{cor:Mrr}; with all weights $1$,
$\det M=1/64=c_4$ and each block of size three is
$\left(\begin{smallmatrix}3/4&1/4&-1/2\\1/4&3/4&-1/2\\-1/2&-1/2&1\end{smallmatrix}\right)$.

\emph{Theorem~\ref{thm:M}(ii) and Corollary~\ref{cor:Gtilde} (exact).} $M$, rebuilt from the flags of
edge flats, is symmetric with all leading principal minors positive for three items with weights
$(m_{12},m_{13},m_{23})=(3,1,2)$ and $(1,1,1)$, the round robin on four items with all weights $1$ and
with the unequal weights above, $K_4$ without the edge $13$, the $4$-cycle with weights $1,2,3,4$ on
$12,23,34,14$, and the round robin on five items with $m_{ij}=(i+2j)/3$, where $\beta=75$. At the
centre $w_c=\deg_m/2$ of the first six, $G(w_c)M^{-1}G(w_c)=M$ holds exactly, and fails at a point
$w_c+\frac13(e_1-e_n)$; the signatures of $G(w_c)$ are $(2,1)$, $(2,1)$, $(6,7)$, $(6,7)$, $(3,4)$ and
$(1,2)$, as Theorem~\ref{thm:signature} gives.

\emph{Corollary~\ref{cor:blocks} (exact).} For eight graphs on four and five items, among them the
star, the triangle $123$ with the edge $34$, the $5$-cycle, $K_{2,3}$ and the $4$-cycle with a fifth item
joined to all four ($\beta=31$): each bounded chamber has exactly one edge vertex, its sign pattern, $M$
vanishes between patterns, the chambers of each pattern are as many as the acyclic orientations of
$\Gamma_\epsilon$ with only sink $n$ (counted by inclusion--exclusion over sinks), and every block is
positive definite; in each graph that has a block of size at least two, some block has a nonzero entry
off the diagonal (control: $M$ is not diagonal). For the
round robin on up to six items the ordered set partitions with a given sign vector are as many as
those orientations of $K_{p,q}$; this is a count, and no matrix is computed for it.

\emph{Theorem~\ref{thm:signature} and Corollary~\ref{cor:signedcount} (exact).} For thirteen weighted graphs (ten graphs; the $4$-cycle, the round robin on four items and $K_{2,3}$
each with two choices of weights), six of them on five items: $\operatorname{tr}(M^{-1}G(w_c))=(-1)^{n-1}$, and the signature of
Theorem~\ref{thm:signature} at $w_c$ and at four interior points $W(\theta)$; at a point with $w_i<0$ for
$i<n$ and at a point far from the polytope it is $(\beta,0)$ (two controls outside the polytope). For the corollary the score equations, saturated by the forms of
$\cD_\Gamma$, are put in shape position for a linear form $s$ with a squarefree eliminant of degree
$\beta$ (Singular), so that its real roots, isolated exactly, are the real solutions; the signs of
$\det J_W$ are decided by ball arithmetic in FLINT. At eight points outside the polytope for each of eight weighted graphs (three items with
three choices of weights; on four items the $4$-cycle, the triangle with a pendant edge, $K_4$ without an
edge, and the round robin with two choices of weights) the identity holds, with up to $13$ real
solutions; where all $13$ are real every sign is negative, and at one point there are $11$ real
solutions, two with positive and nine with negative sign, signed count $-7$ against the signature $(10,3)$. Inside the polytope, at $200$ points
$W(\theta)$ for each of the same eight weighted graphs (up to half with $\theta_i/\theta_n\in\{10^{-3},\frac1{30},\frac13,1,3,30,10^3\}$,
the rest random rationals, drawn with replacement): the signed count is $1$ at every one; three real solutions occur at $82$ points for
the weights $(1,10,100)$, $12$ for the $4$-cycle, $2$ for $K_4$ without an edge and $11$ for the round robin
with unequal weights, and only the positive solution at the other points. So among these $1600$ points
none has more than three real solutions; this sample does not bound the number, as the second example of
Example~\ref{ex:threereal} shows. This check has no control that must fail. The two examples of
Example~\ref{ex:threereal} were each checked on their own: exact real roots after elimination, the
equations verified at $80$ digits, the signs of $\det J_W$, and for the second all seven solutions
distinct with signs adding up to $1$ (control: one real solution at the centre of the polytope).

\emph{Example~\ref{ex:fourcycle} (exact, Singular).} The length of the fibre, of its intersection with
$D$ and with each of the $15$ intersections of the four divisors, the rank of $G(w_0)$ from the flag
sum, and the chain sum; the chart, the singular point and the ideal of $D$ are by hand. Control: at
$(1,\frac43,\frac53,0)$, on $H_{\{4\}}$ and $H_{\{1,4\}}$ and on no pole hyperplane,
inclusion--exclusion over the two divisors gives the corank, $1$; there the fibre meets the boundary at a
point where $\theta_3/\theta_2$ is a unit, a smooth point of $X_\Gamma$ (by hand).

\emph{Theorem~\ref{thm:pole} (exact).} For the same two graphs on four items with unequal weights, at
a random rational point of $H_T$ for every pole set $T$ with $\Gamma[T^c]$ connected: the chamber
forms are expanded in a monomial basis of the Orlik--Solomon algebra from exact values at rational
points, split by $R_X$, and paired in the localization and the contraction by Lam's monomial flag
sums; the result equals $(\ell_TG)|_{H_T}$ computed from the flags of faces through $X_T$, entry by
entry, and its rank is $\kappa_T$ ($1$ or $3$). Control: without the shuffle sign the two sides
differ. The second form of the theorem was checked separately for the round robin on four items with
the unequal weights and the three pole sets of two items, at three points each: the six chambers
with a face on $X_T$ have the six cones of the plane as tangent cones, and $(\ell_TG)|_{H_T}$ equals
$g^T$ on the positively oriented cone forms times the Gram matrix of the two-item problem, entry by
entry; reversing the form of one cone breaks the equality. A comparison with the trace formula close to $H_T$ was not completed, since the Newton
solver did not find the solutions that approach the boundary. A run for five items and sets $T$ of three items,
where both factors have dimension greater than one, did not finish within the time limit of the
computation.

\emph{Theorems~\ref{thm:finite} and~\ref{thm:flat} (exact, Singular).} The ideal of $V_\Gamma$ by
elimination, and a Gröbner basis of $I(V_\Gamma)+(w_i-\overline W_i)$ for a block order with the
$p_e$ first and $w$ kept symbolic; finiteness is read off from leading monomials that are pure powers
of each $p_e$. Finite: three items with weights $(2/3,5/2,7/5)$, the round robin on four items with
all weights $1$ and with unequal weights, $K_4$ without an edge, the $4$-cycle with weights
$(1,1,1,2)$. Control: for the $4$-cycle with weights $(1,1,1,-3)$ around the cycle the leading
monomials give no pure power of one coordinate, and integrality fails. Fibre lengths for the round
robin on four items: $13$ at a general point, on $H_{\{1\}}$, on $H_{\{4\}}$, on
$H_{\{1\}}\cap H_{\{1,2\}}$, on $H_{\{1,2\}}\cap H_{\{1,2,3\}}$, at the vertex $(0,1,2,3)$ of the
permutohedron, at the point of equal scores, and, over $\mathbb F_{32003}$, at a critical value,
where the fibre has $12$ points; on $D_U$ at a point of $H_U$ it has $3$, $1$, $3$, $3$, $1$ points for
$U=\{1\},\{1,2\},\{1,2,3\},\{4\},\{1,3\}$, each reduced, and $10$ or $12$ off the boundary. For $K_4$
without the edge $13$ (weights as above, $\beta=7$) and the
$4$-cycle with weights $1,2,3,4$ ($\beta=3$): the fibre has length $\beta$ at a general point, at a
point of the open orbit of each of the twelve divisors $D_U$, at a point of $D_{\{4\}}$ where the
function $g$ of the proof of Theorem~\ref{thm:flat} vanishes, and at the torus-fixed point of the
orientation $4\to1\to2$, $4\to3\to2$, where $X_\Gamma$ is singular (its cone has four facets); at the
open-orbit points the fibre meets $D_U$ in $\kappa_U\in\{1,3\}$ simple points.

\emph{Proposition~\ref{prop:trees} (exact).} For all $1+3+13+75+541$ bounded chambers of the round
robin on $2$ to $6$ items: a placing triangulation of the cone of cover vectors in integer
arithmetic; every maximal cone is a spanning tree of $H_B$ with determinant $\pm1$, and the tree
sum equals the sum over linear extensions at three random rational points. The numbers of trees
for six items range from $1$ to $16$. Control: dropping one cone breaks the identity.

\emph{Lemma~\ref{lem:length} (exact, Singular, local orderings).} Both sides agree for $k=2,3$ in
regular rings, with a unit $g_i$, with $x_i$ not coordinates and with a repeated factor, and in the
cone $ac=b^2$, which is Cohen--Macaulay and not regular; in the ring of two planes meeting in a
point, which is not Cohen--Macaulay, the two sides are $8$ and $7$ and the colon identity fails.

\emph{Theorems~\ref{thm:boundary} and~\ref{thm:nested} (exact, Singular).} At each point below:
the fibre, its intersection with the reduced union $D$ of the divisors through the point, the part of
the fibre supported on $D$ (by saturation), and the exact corank of $G$. The three-item example:
lengths $3$, $1$, $2$, corank $1$; at $w=(\frac52,\frac72,0)$ the part on $D$ has length $1$. The round
robin on four items, with all weights $1$, the unequal weights or the weights $(5,1,2,2,1,1)$, at
thirteen points: of $D_{\{4\}}$, $D_{\{1,2,4\}}$ and $D_{\{3,4\}}$ where the function $g$ vanishes, of
nested pairs $\{4\}\subset\{3,4\}$ and $\{4\}\subset\{1,2,4\}$ where one or both factors $g_i$ vanish,
with a control point for each, and of the chain $\{4\}\subset\{3,4\}\subset\{2,3,4\}$: the corank equals
the length of $F_w\cap D$ and the right side of \eqref{eq:nested} at all of them, and differs from the
length of the part on $D$ exactly where every $g_i$ vanishes at a boundary point (for the weights
$(5,1,2,2,1,1)$ and $w=(12,-4,4,0)$: corank $5$, part on $D$ of length $6$). For $K_4$ without an edge and the $4$-cycle,
the corank equals the length of $F_w\cap D$ at all the points of the previous paragraph off the pole
hyperplanes, the singular point included. For the round robin on four items with all weights $1$ and
each of the $42$ families of facet sets with a computed drop in \cite[Section~7]{CF}, at a rational
point of the intersection of their hyperplanes and of no other $H_U$: the length of $F_w\cap D$, the
corank, the drop and the right side of \eqref{eq:nested} agree; in $24$ of the families this differs
from the sum $K$ of the $\kappa_S$. For five items with all weights $1$, the right side of
\eqref{eq:nested} equals the drop computed in \cite[Section~7]{CF} for all $233$ families recorded
there, $152$ of them with a chain of two or more sets; and for weights $m_{ij}=(i+2j)/3$ the corank of
the $75\times75$ matrix $G$ equals the right side at points of one hyperplane, of nested pairs and of
a chain of three, with and without a vanishing factor $g_i$.

\appendix

\section{Numerators from trees}\label{sec:trees}

This appendix applies a theorem of Boussicault, Féray, Lascoux and Reiner \cite{BFLR} to the
round robin; nothing in it goes beyond that application. Recall from \cite[Section~2]{CF} that
the bounded chamber $C_B$ of the round robin, for an ordered set partition $B=(B_1,\dots,B_k)$ of
$[n-1]$, is the order polytope of the poset $P_B$ in which $i<j$ when $i\in B_g$, $j\in B_{g'}$,
$g<g'$, in coordinates $r=\epsilon t$, and that its canonical form has coefficient
\[
R_B=\sum_\sigma\frac1{r_{\sigma(1)}(r_{\sigma(2)}-r_{\sigma(1)})\cdots(1-r_{\sigma(n-1)})}
\]
over the linear extensions $\sigma$ of $P_B$ \cite[Proposition~2.1]{CF}. Let $\hat P_B$ be $P_B$ with
a least element $\hat0$ and a greatest element $\hat1$ adjoined, put $r_{\hat0}=0$, $r_{\hat1}=1$,
and let $H_B$ be its Hasse diagram, with an edge $ab$ for each cover $a\lessdot b$ and the form
$\ell_{ab}=r_b-r_a$. These are the facet forms of $C_B$ \cite{StanleyPoset}: $r_i$ for $i\in B_1$,
$r_j-r_i$ for $i\in B_g$, $j\in B_{g+1}$, and $1-r_i$ for $i\in B_k$. Write $R_B=N_B/\prod_{ab\in
H_B}\ell_{ab}$.

For a finite poset $P$ on a set $V$ and variables $x_v$, \cite{BFLR} studies
$\Psi_P(x)=\sum_w\prod_{s=1}^{|V|-1}(x_{w_s}-x_{w_{s+1}})^{-1}$, the sum over the linear extensions
$w$ of $P$, and shows that $\Psi_P$ is the value at $x$ of a valuation on the cone $K_P$ spanned by
the vectors $e_a-e_b$, $a<_Pb$ \cite[Proposition~3.1]{BFLR}; the valuation vanishes on cones of
lower dimension, and on a simplicial cone spanned by a basis $u_1,\dots,u_d$ of the lattice it is
$\prod_i\langle x,u_i\rangle^{-1}$ \cite[Proposition~2.1]{BFLR}. The extreme rays of $K_P$ are the
vectors of the covers \cite[Proposition~5.1]{BFLR}. A set of covers spans a simplicial cone of
full dimension exactly when it is a spanning tree of the Hasse diagram, as the vectors $e_a-e_b$ of
the edges of a graph are independent exactly on its forests; and the cone of a spanning tree is
unimodular, by \cite[Corollary~5.3]{BFLR} applied to the poset that the tree generates, whose Hasse
diagram is the tree.

\begin{proposition}\label{prop:trees}
Let $\mathcal T$ be a triangulation of $K_{\hat P_B}$ whose rays are cover vectors, for instance a
placing triangulation. Each maximal cone of $\mathcal T$ is spanned by the edges of a spanning
tree $T$ of $H_B$, and
\[
R_B=\sum_{T\in\mathcal T}\ \prod_{ab\in T}\frac1{\ell_{ab}},\qquad
N_B=\sum_{T\in\mathcal T}\ \prod_{ab\in H_B\setminus T}\ell_{ab} .
\]
So $N_B$ is a sum of $|\mathcal T|$ products of distinct facet forms, each of the cycle rank
$c(H_B)=|H_B|-n$ of the Hasse diagram, with coefficients $1$; $|\mathcal T|$ is the normalised
volume of the section of the cone by the hyperplane $\sum_v\rho(v)x_v=-1$, where $\rho$ is the rank
function of the graded poset $\hat P_B$ (every cover vector lies on it), the same for every such
triangulation. In particular $N_B>0$ on
the interior of $C_B$, and $\deg N_B\le c(H_B)$.
\end{proposition}

\begin{proof}
The linear extensions of $\hat P_B$ are those of $P_B$ with $\hat0$ first and $\hat1$ last, and each
of the $n$ factors $x_{w_s}-x_{w_{s+1}}$ at $x=(0,r,1)$ is $-\ell$ of the corresponding factor of
$R_B$; so $R_B=(-1)^n\Psi_{\hat P_B}(0,r,1)$. By the valuation property $\Psi_{\hat P_B}=\sum_{T}
\prod_{ab\in T}\langle x,e_a-e_b\rangle^{-1}$, the cones of $\mathcal T$ meeting in lower-dimensional
faces, and $\langle x,e_a-e_b\rangle=-\ell_{ab}$ at $x=(0,r,1)$, which gives the first formula; the
second is the first times $\prod_{H_B}\ell_{ab}$. The number of maximal cones of a unimodular
triangulation is the normalised volume of that section, whose vertices are the cover vectors.
\end{proof}

The bound $\deg N_B\le c(H_B)$ is \cite[Section~2.2]{CF}, there read off from the facet count; it is
strict for $B=(\{1,2\})$, where $N_B=1$ and $c(H_B)=1$. Two more consequences of \cite{BFLR} recover
statements of \cite{CF}. A singleton block $\{s\}$ is a cut vertex of $H_B$, and $\Psi$ factors over
the biconnected components of the Hasse diagram \cite[Corollary~8.3]{BFLR}; this is
\cite[Corollary~2.4]{CF}. When $H_B$ has a planar drawing with all edges upward, that is, when $P_B$ is strongly planar,
Greene's theorem \cite{Greene}, \cite[Theorem~A]{BFLR} gives $N_B$ as a product of the forms
$r_{\max F}-r_{\min F}$ over the bounded regions $F$ of the drawing; for $B=(\{1\},\{2,3,4\})$ the two
regions give $N_B=(1-r_1)^2$, as in the table of \cite[Section~2.2]{CF}. For $B=(\{1,2\},\{3,4\})$ the
diagram $H_B$ is $K_{3,3}$ without the edge $\hat0\hat1$; an upward planar drawing would have $\hat0$ and
$\hat1$ on its outer face and could be completed to a planar drawing of $K_{3,3}$; so Greene's theorem
does not apply, and the numerator
is the irreducible cubic of \cite{CF}; Proposition~\ref{prop:trees} writes it as a sum of
$|\mathcal T|$ cubic monomials in the eight facet forms.

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text,
software and other artifacts of this program were primarily generated by AI coding harnesses
(OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The author designed
and directed the research program. \par
The decision to circulate this note is the author's; the mathematics awaits external verification.
Accordingly the results are offered as \emph{proof candidates pending external review}, and no claim
in this note should be treated as established until that review has occurred.

\end{document}